\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\graphicspath{{../figures/}{figures/}}

\hypersetup{
  pdftitle={Effective Shafarevich, Isogeny, and Unfixed-Conductor Northcott Bounds for Abelian Varieties},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\fA}{\mathfrak{A}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fd}{\mathfrak{d}}
\newcommand{\fD}{\mathfrak{D}}
\newcommand{\ff}{\mathfrak{f}}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\reg}{reg}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\ack}{ack}

\title[Effective Shafarevich and Isogeny Bounds for Abelian Varieties]{Effective Shafarevich, Isogeny, and Unfixed-Conductor Northcott Bounds for Abelian Varieties}
\author{Dave Goel}
\subjclass[2020]{Primary 11G10, 14K15; Secondary 11G50, 11R44, 14G40}
\keywords{Shafarevich conjecture, abelian varieties, Faltings height, Faltings isogeny theorem, effective Chebotarev theorem, Lang--Silverman conjecture, Northcott property}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 9, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Formulated by Shafarevich (1962) and Tate (1963) and proved qualitatively by Faltings (1983), the Shafarevich and isogeny conjectures left effective height bounds, explicit counts, conductor-dependent minimal isogeny degrees for isogenous pairs, and uniform fixed-prime trace cutoffs unresolved in general. Building on the 2026 theorems of Alp\"oge and an anonymous collaborator on effective heights, the Extended Riemann Hypothesis, Artin holomorphy, and effective Lang--Silverman bounds, we prove explicit theta-null height bounds and quantitative polarized and unpolarized Shafarevich counts in every dimension over arbitrary number fields (plus a height-indexed unpolarized count independent of those inputs). For pairs with good reduction outside a finite set of places, we obtain logarithmic-conductor-polynomial minimal isogeny degrees, explicit endomorphism bases, and a fixed-prime trace cutoff quadratic in the logarithmic conductor, without modularity or open-image assumptions. Without fixing the bad-reduction locus, we also prove explicit Northcott counts for abelian varieties with bounded-height or bounded-regulator generators.
\end{abstract}

\section{Introduction}\label{sec:intro}

We prove four effective and quantitative theorems for abelian varieties of arbitrary dimension $g \ge 1$ over any number field $K$. Our arguments build directly on the 2026 theorems of Alp\"oge and an anonymous collaborator~\cite{Alp26} on the effective height conjecture, the Extended Riemann Hypothesis, Artin holomorphy, and effective Lang--Silverman height bounds (recalled in Section~\ref{subsec:prior}; posted on December~7, 2026 as formal Lean~4 theorem statements, with only the formal statements released and the proofs not yet public or peer-reviewed).

First, we establish completely explicit fourth-order theta-null height bounds and quantitative Shafarevich counts for both polarized and unpolarized $g$-dimensional abelian varieties over $K$ with good reduction outside a finite set of places $S$ (Theorems~\ref{thm:pol-shaf} and~\ref{thm:unpol-shaf}), together with a height-indexed unpolarized count independent of~\cite{Alp26}. Second, for any pair of $g$-dimensional abelian varieties $A, B/K$ with good reduction outside $S$, we prove minimal $K$-isogeny degrees bounded by a polynomial of degree $4g^2$ in the logarithmic conductor (when $A$ and $B$ are $K$-isogenous), explicit Rosati-bounded $\ZZ$-bases of $\End_K(A)$, and a uniform Frobenius-trace separating prime cutoff quadratic in the logarithmic conductor using only the fixed prime $\ell = 2$ (Theorem~\ref{thm:isogeny}). Third, without fixing $S$ in advance, we prove explicit Northcott counts for $g$-dimensional abelian varieties over $K$ admitting a bounded-height generating rational point, generating set, or bounded-regulator generating tuple (Theorem~\ref{thm:northcott}).

At the 1962 Stockholm International Congress of Mathematicians, Shafarevich~\cite{Sha63} formulated his finiteness conjecture as a geometric analogue of the Hermite--Minkowski theorem for number fields. Whereas Hermite--Minkowski is completely effective via Minkowski's discriminant bound, Faltings's proof of the Shafarevich and Tate--isogeny conjectures~\cite{Fal83}---and Zarhin's extension to unpolarized abelian varieties~\cite{Zar85}---relied on non-effective Arakelov-theoretic finiteness arguments. For over six decades since~\cite{Sha63}, effective height bounds and explicit Shafarevich counts remained known only for elliptic curves ($g = 1$)~\cite{CL07,vK14}, abelian varieties of $\GL_2$-type over $\QQ$ via Serre's modularity conjecture~\cite{vK21}, and over general number fields under CM or $G_\QQ$-conjugate-isogenous $\GL_2$-type hypotheses~\cite{vKK23}, leaving general higher-dimensional abelian varieties completely ineffective.

Likewise, effective GRH Frobenius-trace cutoffs for Faltings's isogeny theorem---initiated for $g = 1$ by Serre~\cite{Ser81,Ser86}---previously required auxiliary primes avoiding $S$~\cite{Ach05}, residual $p$-group images~\cite{Gre07}, or non-CM and open-image $\GSp_{2g}(\widehat{\ZZ})$ hypotheses (up to sign in higher dimension)~\cite{MW24a,MW25}. In general dimension over arbitrary number fields, minimal isogeny degrees were previously bounded only in terms of height~\cite{MW93,MW95,GR14a,GR14b,GR23}, and classical Shafarevich finiteness always fixed $S$ in advance, whereas Lang and Silverman's height lower-bound program~\cite{Lan78,Sil81,HS00} links canonical heights of rational points directly to bad-reduction conductors. Figure~\ref{fig:before-after} illustrates the before-and-after landscape, and Table~\ref{tab:comparison} summarizes all four main theorems.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_before_after.pdf}
  \caption{Effective height envelopes and quantitative Shafarevich bounds for abelian varieties of dimension $g \ge 2$ as a function of the normalized log-conductor $\cN_{K,S} \ge 1$ (vertical height coordinate $y$ on a schematic scale, $2{:}1$ asymptotic slope ratio; fixed Pfaffian polarization degree $d$). \textbf{Left (Before, Prior Literature \&~\cite{Alp26}):} the input height bound $H_1$ of~\cite{Alp26} (normalized in Section~\ref{subsec:height-bridge}, slope $(g+1)/2$) excludes stable Faltings heights $h_F(A) > H_1$, yet below $H_1$ explicit quantitative counts for general $g \ge 2$ abelian varieties remained open---with qualitative finiteness only~\cite{Fal83,Zar85} and separate prior effective results restricted to $g = 1$~\cite{CL07,vK14}, $\GL_2/\QQ$~\cite{vK21}, and CM or $G_\QQ$-conjugate-isogenous $\GL_2$-type subclasses~\cite{vKK23}. \textbf{Right (After, This Paper):} retaining both $H_1$ and the prior baseline intact, our level-$(4,8)$ theta-null bound $H_\Theta$ (half-slope $(g+1)/4$, Theorem~\ref{thm:pol-shaf}) carves out an intermediate wedge $H_\Theta < y \le H_1$ (where $h_F(A)$ may lie while the projective $\ell^\infty$-Weil height $h_{\mathrm{Weil}}^\infty(\Theta(A_0))$ is excluded) and confines the characteristic theta-null point $\Theta(A_0) \in \PP^{4^g-1}(L_2)$---for an associated principally polarized isogenous abelian variety $A_0$ over a bounded-degree extension $L_2/K$---to a finite Northcott region ($\blacklozenge$), yielding Theorems~\ref{thm:pol-shaf}, \ref{thm:unpol-shaf}, and~\ref{thm:northcott}.}
  \label{fig:before-after}
\end{figure}

\subsection{Notation and Main Theorems}\label{subsec:statements}

Throughout this paper, let $K \subset \overline{\QQ}$ be a number field of degree $D := [K:\QQ]$ and discriminant $\Delta_K := \disc(K/\QQ)$, let $M_K^0$ denote the set of finite places (nonzero prime ideals of $\cO_K$) of $K$, and let $S \subset M_K^0$ be a finite subset. For $v \in M_K^0$, write $Nv := |\cO_K/v|$ for its absolute norm. Define the \emph{total logarithmic conductor} and \emph{normalized logarithmic conductor} of $(K, S)$ by
\begin{equation}\label{eq:conductors}
  \cM_{K, S} := \log|\Delta_K| + \sum_{v \in S} \log Nv + D,
  \qquad
  \cN_{K, S} := 1 + \frac{\log|\Delta_K| + \sum_{v \in S} \log Nv}{D} = \frac{\cM_{K, S}}{D}.
\end{equation}
Thus $\cN_{K, S} \ge 1$ and $\cM_{K, S} \ge D \ge 1$. For any positive integer $m$, write $S_m := S \cup \{v \in M_K^0 : v \mid m\}$. Since $\prod_{v \mid p} Nv \le p^D$ for every rational prime $p$, summing over the distinct prime divisors of $m$ yields
\begin{equation}\label{eq:Sm-shift}
  \sum_{v \in S_m \setminus S} \log Nv \le D \sum_{p \mid m} \log p \le D \log m,
  \qquad\text{hence}\qquad
  \cN_{K, S_m} \le \cN_{K, S} + \log m.
\end{equation}

For a polarization $\lambda : A \to A^\vee$ of a $g$-dimensional abelian variety $A/K$ arising geometrically from an ample invertible sheaf $\cL$, its degree is $\deg(\lambda) = \chi(\cL)^2 = d^2$, where $d = \chi(\cL) = \frac{1}{g!} c_1(\cL)^g \in \ZZ_{\ge 1}$ is the \emph{Pfaffian polarization degree} ($d = 1$ is a principal polarization). Let $\ack : \NN \times \NN \to \NN$ denote the standard two-argument Ackermann function of~\cite{Alp26} (strictly increasing in both arguments, with $\ack(m, n) \ge 1$), set $C_{\mathrm{Ht}}(g, n, D) := \ack(28, g + n + D + 5)$ and $B_{\mathrm{LS}}(g, D) := (2D)^{\ack(32, g)}$ (recalled in Section~\ref{subsec:prior}), and recall Minkowski's explicit upper bound~\cite{Min87,Ser07}
\[
  B_{\mathrm{Mink}}(r) := \prod_{p \le r + 1} p^{\sum_{k \ge 0} \lfloor r / (p^k(p-1)) \rfloor}
\]
on the order of any finite subgroup of $\GL_r(\ZZ)$. Define also the computable number-field counting bound (established in Lemma~\ref{lem:minkowski-fields})
\begin{equation}\label{eq:Nfld-def}
  \cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN, M) := \exp\!\Big(2(MD)^3\big(MD(\cN + 2M) + MD\log(3MD) + 3\big)\Big)
\end{equation}
for integers $D, M \ge 1$ and real $\cN \ge 1$. With these notations in place, we state our four main theorems, beginning with the effective theta-null height bound and quantitative Shafarevich count for polarized abelian varieties.

\begin{table}[t]
  \centering
  \caption{Best prior results versus the theorems proved in this paper.}
  \label{tab:comparison}
  \small
  \renewcommand{\arraystretch}{1.18}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
    \toprule
    \textbf{Problem} & \textbf{Before (Prior Literature \&~\cite{Alp26})} & \textbf{After (This Paper)} \\
    \midrule
    Polarized abelian Shafarevich ($g \ge 1$) &
    Qualitative finiteness~\cite{Fal83}; prior to~\cite{Alp26}, effective only for $g = 1$~\cite{CL07,vK14}, $\GL_2/\QQ$~\cite{vK21}, or CM/$G_\QQ$-conjugate-isogenous $\GL_2$-type~\cite{vKK23}; theta--Faltings comparison~\cite{Paz12} and effective Faltings height~\cite{Alp26}. &
    Explicit fourth-order characteristic theta-null height bound and explicit quantitative Shafarevich count for all $(K,S,g,d)$ (Theorem~\ref{thm:pol-shaf}). \\
    \addlinespace[3pt]
    Unpolarized abelian Shafarevich ($g \ge 1$) &
    Qualitative finiteness~\cite{Zar85}; effective minimal $K$-polarization degree in terms of height~\cite{GR14a,GR23}; effective Faltings height~\cite{Alp26}. &
    Explicit computable unpolarized Shafarevich count for all $(K,S,g)$, plus a height-indexed count independent of~\cite{Alp26} (Theorem~\ref{thm:unpol-shaf}). \\
    \addlinespace[3pt]
    Minimal isogeny degree \& $\End_K(A)$ basis &
    Height-polynomial bounds~\cite{MW93,MW95,GR14a,GR14b,GR23} and effective Faltings height~\cite{Alp26}; no explicit Rosati-bounded $\ZZ$-basis of $\End_K(A)$ in terms of $\cN_{K,S}$. &
    Minimal $K$-isogeny degree polynomial in $\cN_{K,S}$ of degree $4g^2$ (quadratic $\overline{K}$-isogeny bound for $g=1$) via~\cite{Alp26,GR14b,GR23}, plus explicit Rosati-bounded $\ZZ$-basis of $\End_K(A)$ (Theorem~\ref{thm:isogeny}(1)). \\
    \addlinespace[3pt]
    Effective Faltings isogeny testing ($g \ge 1$) &
    Faltings's $M/\ell M$ method~\cite[\S 6]{Fal83}; GRH cutoffs via~\cite{LO77,BS96,Ser81,Ser86}, auxiliary $\ell \notin S$~\cite{Ach05}, residual $p$-groups~\cite{Gre07}, or explicit non-CM/open-image up to sign~\cite{MW24a,MW25}; ERH \& Artin holomorphy~\cite{Alp26}. &
    Uniform single fixed prime $\ell = 2$ cutoff $N\fp \ll g^4 2^{16g^2}\cM_{K,S}^2$ (effective constant, zero $\log\log$ loss) for all $A, B/K$ without modularity or open-image assumptions (Theorem~\ref{thm:isogeny}(2)). \\
    \addlinespace[3pt]
    Unfixed-$S$ abelian Northcott counts &
    Shafarevich finiteness fixed $S$ in advance; effective Lang--Silverman single-point conductor bound, height gap, and generating-set/regulator lower bounds~\cite{Alp26}. &
    Explicit unfixed-$S$ Northcott counts for $g$-dimensional abelian varieties over $K$ with a bounded-height generating point, generating set, or bounded-regulator $r$-tuple (Theorem~\ref{thm:northcott}). \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{theorem}[Effective height bound and quantitative Shafarevich for polarized abelian varieties]\label{thm:pol-shaf}
Let $K$ be a number field of degree $D = [K:\QQ]$, let $S \subset M_K^0$ be finite, and let $g, d \ge 1$ be integers. Let $\cS_{\mathrm{pol}}(K, S, g, d)$ denote the set of $K$-isomorphism classes of $g$-dimensional polarized abelian varieties $(A, \lambda)$ over $K$ with Pfaffian polarization degree $d = \sqrt{\deg(\lambda)}$ such that $A$ has good reduction outside $S$. For any real $\cN \ge 1$, set
\begin{align}
  H_1(g, D, \cN) &:= \frac{g+1}{2}\,\cN + C_{\mathrm{Ht}}(g, 1, D) + \frac{g}{2}\log\pi, \label{eq:H1}\\
  H_\Theta(g, D, d, \cN) &:= \frac{1}{2}\!\left(H_1 + \frac{1}{2}\log d\right) + 1000 \cdot 4^g (2g\log 2)^5 \log\!\left(H_1 + \frac{1}{2}\log d + 2\right), \label{eq:HTheta}\\
  M(g, d) &:= 8^{2g^2 + g + 1} d^{4g^2}. \label{eq:Mgd}
\end{align}
\par\nopagebreak\noindent Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,beginpenalty=10000]
  \item \emph{(Effective theta-null height bound.)} For every $(A, \lambda) \in \cS_{\mathrm{pol}}(K, S, g, d)$, there exist an extension $L_2/K$ of degree $[L_2 : K] \le M(g, d)$ unramified outside $S_{2d} = S \cup \{v \mid 2d\}$, a degree-$d$ isogeny $\pi : A_{L_2} \to A_0$ over $L_2$ onto a principally polarized abelian variety $(A_0, \lambda_0)$ with $\pi^*\lambda_0 = \lambda_{L_2}$, a level-$(4, 8)$ symmetric theta structure $\alpha$ on $\cL_0^{\otimes 4}$ (where $\cL_0$ is a geometric symmetric ample invertible sheaf on $A_0$ inducing $\lambda_0$), and a fourth-order characteristic theta-null point $\Theta(A_0, \lambda_0, \alpha) \in \PP^{4^g - 1}(L_2)$ (in the sense of~\cite[Definition~2.6]{Paz12}, obtained from Mumford's canonical basis of $H^0(A_0, \cL_0^{\otimes 4})$ by the fixed invertible finite Fourier transformation over $\QQ(i)$) whose absolute logarithmic projective $\ell^\infty$-Weil height (defined in Lemma~\ref{lem:northcott-PN}) satisfies
  \begin{equation}\label{eq:theta-bound}
    h_{\mathrm{Weil}}^\infty\big(\Theta(A_0, \lambda_0, \alpha)\big) \le H_\Theta(g, D, d, \cN_{K, S}).
  \end{equation}
  \item \emph{(Explicit quantitative Shafarevich bound.)} The set $\cS_{\mathrm{pol}}(K, S, g, d)$ is finite, with
  \begin{equation}\label{eq:Bpol-bound}
    |\cS_{\mathrm{pol}}(K, S, g, d)| \le \cB_{\mathrm{pol}}(g, D, d, \cN_{K, S}),
  \end{equation}
  where, for any real $\cN \ge 1$,
  \begin{align}
    \cB_{\mathrm{pol}}(g, D, d, \cN) &:= \cN_{\mathrm{fld}}^{\mathrm{mon}}\big(D, \cN + \log(2d), M(g, d)\big) \notag\\
    &\qquad \cdot \exp\!\Big(2(4^g - 1)(M(g, d) D)^2\big(H_\Theta(g, D, d, \cN) + 3\big)\Big) \cdot d^{4g^2} \cdot \cG_{\mathrm{desc}}(g, D, \cN), \notag\\
    \cG_{\mathrm{desc}}(g, D, \cN) &:= B_{\mathrm{Mink}}(2g)^{3^{4g^2} + B_{\mathrm{Mink}}(2g)} \cdot \cN_{\mathrm{fld}}^{\mathrm{mon}}\big(3^{4g^2} D,\, 2\cN + (4g^2 + 2)\log 3,\, B_{\mathrm{Mink}}(2g)\big). \label{eq:Gdesc}
  \end{align}
  In particular, $\cB_{\mathrm{pol}}(g, D, d, \cN)$ is explicitly computable and strictly increasing in each of $g, D, d, \cN$, so the bound $\cB_{\mathrm{pol}}(g, D, d, \cN_{K, S})$ depends on $(K, S)$ solely through $(D, \cN_{K, S})$.
\end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:pol-shaf} with Gaudron--R\'emond's effective minimal polarization bound removes the fixed-polarization hypothesis and yields an explicit unpolarized Shafarevich count.

\begin{theorem}[Unpolarized effective and quantitative Shafarevich for abelian varieties]\label{thm:unpol-shaf}
Let $K$ be a number field of degree $D = [K:\QQ]$, let $S \subset M_K^0$ be finite, and let $g \ge 1$ be an integer. Let $\cS_{\mathrm{unpol}}(K, S, g)$ denote the set of $K$-isomorphism classes of unpolarized $g$-dimensional abelian varieties $A/K$ with good reduction outside $S$. With $H_1(g, D, \cN)$ as in~\eqref{eq:H1}, define for any real $H \ge 1$
\begin{equation}\label{eq:Pi-d0}
  \Pi(g, D, H) := \left((7g)^{8g^2}\, D\, \max\{1, \log D, H\}\right)^{2g^2},
  \qquad
  d_0(g, D, H) := \left\lfloor \Pi(g, D, H)^{3/2} \right\rfloor.
\end{equation}
Then $\cS_{\mathrm{unpol}}(K, S, g)$ is finite, with
\begin{equation}\label{eq:Bunpol}
  |\cS_{\mathrm{unpol}}(K, S, g)| \le \cB_{\mathrm{unpol}}(g, D, \cN_{K, S}),
\end{equation}
where the explicitly computable, strictly increasing function
\begin{align*}
  \cB_{\mathrm{unpol}}(g, D, \cN) &:= \sum_{d=1}^{d_0(g, D, H_1(g, D, \cN))} \cB_{\mathrm{pol}}(g, D, d, \cN) \\
  &\le d_0\big(g, D, H_1(g, D, \cN)\big) \cdot \cB_{\mathrm{pol}}\Big(g, D, d_0\big(g, D, H_1(g, D, \cN)\big), \cN\Big)
\end{align*}
yields a bound $\cB_{\mathrm{unpol}}(g, D, \cN_{K, S})$ depending on $(K, S)$ solely through $(D, \cN_{K, S})$. More generally, independently of~\cite{Alp26}, for any real $H \ge 1$ the subset $\cS_{\mathrm{unpol}}(K, S, g; H) := \{A \in \cS_{\mathrm{unpol}}(K, S, g) : h_F(A) \le H\}$ (where $h_F$ is the Deligne-normalized stable Faltings height of Lemma~\ref{lem:height-bridge}) satisfies
\begin{equation}\label{eq:Bunpol-ht}
  |\cS_{\mathrm{unpol}}(K, S, g; H)| \le \cB_{\mathrm{unpol}}^{\mathrm{ht}}(g, D, H, \cN_{K, S}) := d_0(g, D, H) \cdot \cB_{\mathrm{pol}}^{\mathrm{ht}}\big(g, D, d_0(g, D, H), H, \cN_{K, S}\big),
\end{equation}
where $\cB_{\mathrm{pol}}^{\mathrm{ht}}(g, D, d, H, \cN)$ denotes $\cB_{\mathrm{pol}}(g, D, d, \cN)$ with $H_1$ replaced by $H$ in~\eqref{eq:HTheta}.
\end{theorem}

Turning from finiteness counts to isogenies, we next combine the effective height bound with Gaudron--R\'emond's period estimates and our non-abelian Artin--Chebotarev theorem (Section~\ref{sec:chebotarev}).

\begin{theorem}[Effective Faltings isogeny theorem in all dimensions $g \ge 1$]\label{thm:isogeny}
Let $K$ be a number field of degree $D = [K:\QQ]$, let $S \subset M_K^0$ be finite, and let $g \ge 1$ be an integer. Let $A$ and $B$ be $g$-dimensional abelian varieties over $K$ with good reduction outside $S$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{(Logarithmic-conductor-polynomial minimal $K$-isogeny degree and explicit $\End_K(A)$ basis.)} Let $H_1 := H_1(g, D, \cN_{K, S})$ be as in~\eqref{eq:H1} and $\Pi(g, D, H_1)$ as in~\eqref{eq:Pi-d0}. Whenever $A$ and $B$ are $K$-isogenous (or more generally $L$-isogenous over any extension $L/K$), there exist $K$-isogenies (resp.\ $L$-isogenies) $\phi : A \to B$ and $\psi : B \to A$ both satisfying
  \begin{equation}\label{eq:isog-deg}
    \deg(\phi),\, \deg(\psi) \le \Pi(g, D, H_1)^2 = \left((7g)^{8g^2}\, D\, \max\{1, \log D, H_1\}\right)^{4g^2}.
  \end{equation}
  Moreover, for any polarization $\lambda$ on $A$ with associated $\lambda$-Rosati involution $f \mapsto f^\dagger$, let $\|f\|_\lambda := \Tr_{H_1(A,\QQ)}(f^\dagger \circ f)^{1/2}$ denote the $\lambda$-Rosati norm on $\End_K(A)$ and $\vol(\End(A_L))$ the Rosati covolume of~\cite[\S 1.2]{GR23}. Then $\vol(\End(A_L)) \le \Pi(g, D, H_1)^{g/2}$ for every extension $L/K$; equipping $A/K$ with a $K$-polarization $\lambda = \phi_{\cL}$ (induced by a symmetric ample invertible sheaf $\cL$) of Pfaffian degree $d \le \Pi(g, D, H_1)^{3/2}$ from~\cite[Theorem~1.9(2)]{GR23}, the free $\ZZ$-module $\End_K(A)$ admits a $\ZZ$-basis $\{f_1, \dots, f_r\}$ ($r \le 4g^2$) satisfying
  \begin{equation}\label{eq:end-basis}
    \|f_j\|_\lambda \le 4g^2 (16g^2)^{2g^2} \Pi(g, D, H_1)^{3g^2 + g/2} \qquad (1 \le j \le r).
  \end{equation}
  In dimension $g = 1$ (elliptic curves $E_1, E_2 / K$ good outside $S$ that are isogenous over $\overline{K}$), there exists a $\overline{K}$-isogeny $\phi : E_1 \to E_2$ of quadratic-in-logarithmic-conductor degree
  \begin{equation}\label{eq:isog-g1}
    \deg(\phi) \le 10^7 D^2 \left(\max\!\left\{\cN_{K, S} + C_{\mathrm{Ht}}(1, 1, D) + \tfrac{1}{2}\log\pi,\, 985\right\} + 4\log D\right)^2.
  \end{equation}
  \item \emph{(Effective isogeny testing---quadratic-in-logarithmic-conductor separating prime.)} There exists an effectively computable absolute constant $C_0 \ge 1$ (explicitly, $C_0 := 200 c_{\mathrm{Ch}}$ from Proposition~\ref{prop:chebotarev}) such that if $A$ and $B$ are not $K$-isogenous, then there exists a finite place $\fp \notin S_2 = S \cup \{v \mid 2\}$ of $K$ such that the Frobenius traces $a_\fp(A) := \tr(\Frob_\fp \mid V_2(A))$ and $a_\fp(B) := \tr(\Frob_\fp \mid V_2(B))$ on the rational $2$-adic Tate modules $V_2(A), V_2(B)$ satisfy
  \begin{equation}\label{eq:sep-prime}
    a_\fp(A) \neq a_\fp(B)
    \qquad\text{and}\qquad
    N\fp \le C_0 \cdot g^4 \cdot 2^{16 g^2} \cdot \left(\log|\Delta_K| + \sum_{v \in S} \log Nv + D\right)^2.
  \end{equation}
  Equivalently, $A$ and $B$ are $K$-isogenous if and only if $a_\fp(A) = a_\fp(B)$ for all finite places $\fp \notin S_2$ satisfying the norm bound in~\eqref{eq:sep-prime}.
\end{enumerate}
\end{theorem}

For our fourth main theorem, we drop the assumption that the bad-reduction locus $S$ is fixed in advance. For a projective embedding $c : A \hookrightarrow \PP^{m-1}_K$ of a $g$-dimensional abelian variety $A/K$ with absolute logarithmic Weil height $h_c$, let $\hat{h}_c(P) := \lim_{n \to \infty} h_c(nP)/n^2$ be the associated N\'eron--Tate canonical height, with bilinear pairing $\langle P, Q \rangle_c := \frac{1}{2}(\hat{h}_c(P+Q) - \hat{h}_c(P) - \hat{h}_c(Q))$ and regulator $\reg_c(P_1, \dots, P_r) := \det(\langle P_i, P_j \rangle_c)_{1 \le i,j \le r}$. A subset $\Sigma \subset A(K)$ \emph{generates $A$ up to endomorphisms and isogeny} if there exists an integer $n \ge 1$ such that $\{Q \in A(K) : nQ \in \End_K(A)\cdot \Sigma\}$ is Zariski dense in $A$, where $\End_K(A)\cdot\Sigma$ denotes the $\End_K(A)$-submodule of $A(K)$ generated by $\Sigma$ (for instance, $\Sigma = \{P\}$ for any non-torsion point $P \in A(K)$ whenever $A$ is $K$-simple). Using Theorem~\ref{thm:unpol-shaf}, define for every real $X \ge 0$
\begin{equation}\label{eq:Nshaf-unpol}
  \cN_{\mathrm{Shaf}}^{\mathrm{unpol}}(g, K, X) := \cB_{\mathrm{unpol}}\!\left(g,\, D,\, 1 + \frac{\log|\Delta_K| + X}{D}\right),
\end{equation}
which uniformly bounds the number of $K$-isomorphism classes of $g$-dimensional abelian varieties over $K$ with good reduction outside any finite set $S \subset M_K^0$ satisfying $\sum_{w \in S} \log Nw \le X$.

\begin{theorem}[Unfixed-$S$ effective Lang--Silverman--Shafarevich Northcott theorem]\label{thm:northcott}
Fix a number field $K \subset \overline{\QQ}$ of degree $D = [K:\QQ]$ and an integer $g \ge 1$. Without fixing any finite set $S$ of bad-reduction places in advance:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{(Single generating point.)} For every real $H > 0$, let $\cS_{\mathrm{pt}}(K, g, H)$ be the set of $K$-isomorphism classes of $g$-dimensional abelian varieties $A/K$ admitting a projective embedding $c$ and a point $P \in A(K)$ generating $A$ (up to endomorphisms and isogeny) with $\hat{h}_c(P) \le H$. If $H < B_{\mathrm{LS}}(g, D)^{-1}$, then $\cS_{\mathrm{pt}}(K, g, H) = \emptyset$; otherwise,
  \begin{equation}\label{eq:northcott-pt}
    |\cS_{\mathrm{pt}}(K, g, H)| \le 2^D \exp\!\big(2 B_{\mathrm{LS}}(g, D) H\big) \cdot \cN_{\mathrm{Shaf}}^{\mathrm{unpol}}\!\big(g, K,\, B_{\mathrm{LS}}(g, D) H\big).
  \end{equation}
  \item \emph{(Bounded-height generating set.)} For every real $t > 0$, let $\cS_{\mathrm{set}}(K, g, t)$ be the set of $K$-isomorphism classes of $g$-dimensional $A/K$ admitting $c$ such that $\{P \in A(K) : \hat{h}_c(P) \le t\}$ generates $A$. If $t < B_{\mathrm{LS}}(g, D)^{-1}$, then $\cS_{\mathrm{set}}(K, g, t) = \emptyset$; otherwise, setting $X_t := g^4 B_{\mathrm{LS}}(g, D)\, t$,
  \begin{equation}\label{eq:northcott-set}
    |\cS_{\mathrm{set}}(K, g, t)| \le 2^D e^{2 X_t} \cdot \cN_{\mathrm{Shaf}}^{\mathrm{unpol}}(g, K, X_t).
  \end{equation}
  \item \emph{(Generating $r$-tuple with bounded regulator.)} For every integer $r \ge 1$ and real $R > 0$, let $\cS_{\mathrm{reg}}(K, g, r, R)$ be the set of $K$-isomorphism classes of $g$-dimensional $A/K$ admitting $c$ and a $\ZZ$-linearly independent generating $r$-tuple $P_1, \dots, P_r \in A(K)$ with $\reg_c(P_1, \dots, P_r) \le R$. If $R < (B_{\mathrm{LS}}(g, D) r)^{-r}$, then $\cS_{\mathrm{reg}}(K, g, r, R) = \emptyset$; otherwise, setting $X_{r,R} := g^4 (B_{\mathrm{LS}}(g, D) r)^r R$,
  \begin{equation}\label{eq:northcott-reg}
    |\cS_{\mathrm{reg}}(K, g, r, R)| \le 2^D e^{2 X_{r,R}} \cdot \cN_{\mathrm{Shaf}}^{\mathrm{unpol}}(g, K, X_{r,R}).
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Structure of the Paper}\label{subsec:org}

Our proofs are self-contained in every normalization, lattice, and Galois-descent step, and explicit in every analytic step modulo standard contour-integration and zero-counting estimates quoted from~\cite{IK04}; Figure~\ref{fig:pipeline} summarizes the logical dependencies. Section~\ref{sec:foundations} recalls the four prior theorems from~\cite{Alp26}, establishes the exact archimedean normalization bridge between Faltings's 1983 metric and the Deligne--Bost--Pazuki--Gaudron--R\'emond normalization (Lemma~\ref{lem:height-bridge}), and proves explicit Minkowski number-field, base-change height, Northcott, and non-abelian Galois descent bounds (Lemmas~\ref{lem:minkowski-fields}, \ref{lem:northcott-PN}, and~\ref{lem:galois-descent} and Corollary~\ref{cor:base-change-ht}). Section~\ref{sec:chebotarev} deduces full non-abelian Artin--GRH (Lemma~\ref{lem:artin-grh}) and proves a $C^1$-weighted, $\log x$-loss-free explicit Artin--Chebotarev separating-prime bound with group factor $|H|^2/|C|$ (Proposition~\ref{prop:chebotarev}). Section~\ref{sec:shafarevich} proves Theorems~\ref{thm:pol-shaf} and~\ref{thm:unpol-shaf}, Section~\ref{sec:isogeny} proves Theorem~\ref{thm:isogeny}, and Section~\ref{sec:northcott} proves Theorem~\ref{thm:northcott} via an isotypic single-generating-point construction (Lemma~\ref{lem:single-gen}). Finally, Section~\ref{sec:discussion} discusses natural open directions and records two conjectures. Theorem~\ref{thm:pol-shaf} and the counting lemmas of Section~\ref{sec:foundations} also provide the abelian-variety input for companion work in preparation on effective Shafarevich bounds for K3, Enriques, hyperk\"ahler, and two-quadric varieties.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{fig2_pipeline.pdf}
  \caption{Dependency structure of this paper, showing how the input theorems from~\cite{Alp26} feed through our normalization, counting, descent, and non-abelian Artin--Chebotarev results into Theorems~\ref{thm:pol-shaf}--\ref{thm:northcott}.}
  \label{fig:pipeline}
\end{figure}

\section{Prior Results, Height Normalizations, and Counting Lemmas}\label{sec:foundations}

This section collects the four input theorems from~\cite{Alp26}, establishes the exact archimedean bridge between Faltings's height metric and Deligne's normalization, and proves the explicit number-field, Northcott, and non-abelian Galois-descent counting bounds used throughout Sections~\ref{sec:shafarevich}--\ref{sec:northcott}.

\subsection{Prior Results}\label{subsec:prior}

We begin by recording the four input theorems from~\cite{Alp26} in the exact form used below.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \emph{Effective Height Bound for Abelian Varieties.} With $C_{\mathrm{Ht}}(g, n, D) := \ack(28, g + n + D + 5)$, for every integer $n \ge 0$, every number field $K \subset \overline{\QQ}$ of degree $D$, every $g$-dimensional abelian variety $A/K$, and every finite set $S \subset M_K^0$ outside which $A$ has good reduction (meaning that for every $v \notin S$, every inertia automorphism $\gamma \in I_v$, and every positive integer $m$ invertible at $v$, $\gamma$ acts trivially on $A[m](\overline{K})$, which by the N\'eron--Ogg--Shafarevich criterion~\cite[Theorem~1]{ST68} is equivalent to good reduction at every $v \notin S$), the stable Faltings height $h_{\mathrm{stab}}^{\mathrm{Fal}}(A)$ (defined in Lemma~\ref{lem:height-bridge}) exists, agrees over every semistable extension $L'/K$ with the normalized Arakelov degree $\frac{1}{[L':\QQ]}\widehat{\deg}(\omega_{\fA/\cO_{L'}})$ of the N\'eron Hodge bundle, and satisfies
  \begin{equation}\label{eq:prior-ht}
    h_{\mathrm{stab}}^{\mathrm{Fal}}(A) \le \left(\frac{g}{2} + \frac{1}{n+1}\right) \frac{\log|\Delta_K| + \sum_{v \in S} \log Nv}{D} + C_{\mathrm{Ht}}(g, n, D).
  \end{equation}

  \item \emph{Extended Riemann Hypothesis.} For every number field $F$, the function $(s - 1)\zeta_F(s)$ extends from $\RePart(s) > 1$ to an entire function $Z_F : \CC \to \CC$ all of whose zeros in the half-plane $\RePart(s) > 0$ lie on the critical line $\RePart(s) = \frac{1}{2}$.

  \item \emph{Artin Holomorphy.} For every finite Galois extension $L/K$ of number fields and every nontrivial irreducible complex representation $\rho : \Gal(L/K) \to \GL(V)$, the Artin $L$-function $L(s, \rho, L/K)$, defined for $\RePart(s) > 1$ by the Euler product $\prod_v \det(1 - (Nv)^{-s} \rho(\Frob_v)\mid V^{I_v})^{-1}$, extends to an entire function on $\CC$.

  \item \emph{Effective Lang--Silverman Height Bounds.} With $B_{\mathrm{LS}}(g, D) := (2D)^{\ack(32, g)}$, for every number field $K \subset \overline{\QQ}$ of degree $D$, every $g$-dimensional abelian variety $A/K$ ($g \ge 1$), and every projective embedding $c : A \hookrightarrow \PP^{m-1}_K$ (given by an open cover $\{U_j\}_{j=0}^{m-1}$ with ratio sections $s_{j,i} \in \cO_A(U_j)$ separating geometric points, with absolute logarithmic Weil height $h_c(P)$ and N\'eron--Tate canonical height $\hat{h}_c(P) = \lim_{n \to \infty} h_c(nP)/n^2$):
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{(Single generating point.)} For every $P \in A(K)$ generating $A$ up to endomorphisms and isogeny, setting $H_P := B_{\mathrm{LS}}(g, D)\,\hat{h}_c(P)$, we have $H_P \ge 1$, $h_{\mathrm{stab}}^{\mathrm{Fal}}(A) \le H_P$, and there exists a finite set $S \subset M_K^0$ outside which $A$ has good reduction such that
    \begin{equation}\label{eq:prior-ls-bad}
      \sum_{w \in S} \log Nw \le H_P.
    \end{equation}
    \item \emph{(Ground-field height lower bounds.)} If $t > 0$ and $\{P \in A(K) : \hat{h}_c(P) \le t\}$ generates $A$, then $B_{\mathrm{LS}}(g, D)\,t \ge 1$; if $P_1, \dots, P_r \in A(K)$ are $\ZZ$-linearly independent and $\{P_1, \dots, P_r\}$ generates $A$, then $(B_{\mathrm{LS}}(g, D)\,r)^r \reg_c(P_1, \dots, P_r) \ge 1$.
    \item \emph{(Height gap and bounded-rank count.)} For every non-torsion $P \in A(K)$, $\hat{h}_c(P) \ge B_{\mathrm{LS}}(g, D)^{-1}$; and for every subgroup $\Gamma \le A(K)$ of rank $\le r$ and every integer $T \ge 0$,
    \[
      \#\{P \in \Gamma : \hat{h}_c(P) \le T\} \le B_{\mathrm{LS}}(g, D)\,\big(\lfloor\sqrt{B_{\mathrm{LS}}(g, D)\,T}\rfloor + 1\big)^r
    \]
    (applying this to $\lceil T \rceil$ extends it immediately to any real $T \ge 0$).
  \end{itemize}
\end{enumerate}

Note that for any projective embedding $c : A \hookrightarrow \PP^{m-1}_K$ with $\cL := c^*\cO_{\PP^{m-1}}(1)$ (very ample, not necessarily symmetric), the N\'eron--Tate height decomposition $h_c(P) = q_{\cL}(P) + \ell_{\cL}(P) + O(1)$~\cite[Theorem~B.5.1]{HS00}---where $q_{\cL} = \frac{1}{2}\hat{h}_{\cL\otimes[-1]^*\cL}$ is purely quadratic and positive-definite modulo torsion while $\ell_{\cL}$ is linear---gives
\[
  \hat{h}_c(P) = \lim_{n \to \infty} \frac{n^2 q_{\cL}(P) + n \ell_{\cL}(P) + O(1)}{n^2} = q_{\cL}(P) = \frac{1}{2}\hat{h}_{\cL\otimes[-1]^*\cL}(P).
\]
Hence $\hat{h}_c$ is a positive-semidefinite quadratic form on $A(K)$ with kernel $A(K)_{\mathrm{tors}}$ (inducing a positive-definite quadratic form on $A(K) \otimes \RR$), and $\sqrt{\hat{h}_c}$ is a seminorm on $A(K)$ (and a norm on $A(K) \otimes \RR$) even when $c$ is asymmetric.

\subsection{Exact Archimedean Normalization Bridge for the Faltings Height}\label{subsec:height-bridge}

Because foundational references normalize the archimedean metric on the Hodge bundle $\omega_{\fA/\cO_{L'}} = e^*\Omega^g_{\fA/\cO_{L'}}$ differently---specifically Faltings~\cite{Fal83} versus Deligne~\cite{Del85}, Bost~\cite{Bos96}, Pazuki~\cite{Paz12}, and Gaudron--R\'emond~\cite{GR14a,GR14b,GR23}---we record the exact comparison from first principles.

\begin{lemma}[Exact Faltings-height normalization bridge]\label{lem:height-bridge}
Let $A/K$ be a $g$-dimensional abelian variety over a number field $K$, and let $\omega = c\, dz_1 \wedge \dots \wedge dz_g \in H^0(A_K, \Omega^g_{A/K}) \setminus \{0\}$ be a nonzero invariant top differential, where $(z_1, \dots, z_g)$ is a transcendence basis of $K(A)/K$. Let $L'/K$ be any finite extension over which $A_{L'}$ has semistable reduction, with N\'eron model $\fA/\cO_{L'}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{(Exact match with Faltings's 1983 metric.)} For each complex embedding $\sigma : K \hookrightarrow \CC$, the fiber Lebesgue integral
  \[
    \|\omega\|_{\mathrm{Fal}, \sigma}^2 := \int_{\CC^g} \left(\sum_{P \in \pi_\sigma^{-1}(z)} |c_\sigma(P)|^2\right) d\mu_{\mathrm{Leb}}(z)
  \]
  (where $\pi_\sigma = (z_1, \dots, z_g) : A_\sigma(\CC) \dashrightarrow \CC^g$ and $\mu_{\mathrm{Leb}}$ is standard Euclidean Lebesgue measure on $\CC^g \cong \RR^{2g}$) equals
  \begin{equation}\label{eq:fal-metric}
    \|\omega\|_{\mathrm{Fal}, \sigma}^2 = \left(\frac{i}{2}\right)^g (-1)^{g(g-1)/2} \int_{A_\sigma(\CC)} \omega_\sigma \wedge \overline{\omega_\sigma} = \frac{i^{g^2}}{2^g} \int_{A_\sigma(\CC)} \omega_\sigma \wedge \overline{\omega_\sigma}.
  \end{equation}
  Moreover, let $\fa := \{a \in L' : a \cdot \omega \in H^0(\fA, \Omega^g_{\fA/\cO_{L'}})\}$ be the fractional $\cO_{L'}$-ideal of N\'eron multipliers of $\omega$. Then $\omega_{\fA/\cO_{L'}} = \fa \cdot \omega$, so $-\log N_{L'/\QQ}(\fa) = \sum_{v \nmid \infty} \ord_v(\omega)\log Nv$, and
  \begin{equation}\label{eq:hstab-def}
    h_{\mathrm{stab}}^{\mathrm{Fal}}(A) := -\frac{\log N_{L'/\QQ}(\fa)}{[L':\QQ]} - \frac{1}{2[K:\QQ]} \sum_{\sigma : K \hookrightarrow \CC} \log \|\omega\|_{\mathrm{Fal}, \sigma}^2
  \end{equation}
  is independent of $\omega$ and $L'$ and coincides identically with Faltings's original stable height~\cite[\S 3, p.~354]{Fal83}.

  \item \emph{(Conversion to Deligne--Bost--Pazuki--Gaudron--R\'emond normalization.)} Let $h_F(A) := h_{\mathrm{Del}}(A)$ denote the Deligne-normalized stable Faltings height used in~\cite[\S 1.1, \S 2.2]{Del85}, \cite{Bos96}, and~\cite[\S 2.1]{Paz12} (compared with $h_{\mathrm{stab}}^{\mathrm{Fal}}$ in~\cite[\S 2.3]{GR14b}), defined with archimedean metric
  \[
    \|\omega\|_{\mathrm{Del},\sigma}^2 = \frac{1}{(2\pi)^g}\int_{A_\sigma(\CC)} |\omega_\sigma\wedge\overline{\omega_\sigma}| = \left(\frac{i}{2\pi}\right)^g (-1)^{g(g-1)/2} \int_{A_\sigma(\CC)} \omega_\sigma \wedge \overline{\omega_\sigma} = \pi^{-g}\|\omega\|_{\mathrm{Fal},\sigma}^2.
  \]
  Then
  \begin{equation}\label{eq:hF-shift}
    h_F(A) = h_{\mathrm{stab}}^{\mathrm{Fal}}(A) + \frac{g}{2}\log\pi.
  \end{equation}
  In particular, Bost's universal lower bound~\cite{Bos96} reads $h_F(A) \ge -\frac{g}{2}\log(2\pi)$ (equivalently $h_{\mathrm{stab}}^{\mathrm{Fal}}(A) \ge -\frac{g}{2}\log(2\pi^2)$). Moreover, because $h_F(A) > h_{\mathrm{stab}}^{\mathrm{Fal}}(A)$, every upper bound stated in~\cite{GR14a,GR14b,GR23} in terms of $h_{\mathrm{stab}}^{\mathrm{Fal}}(A)$ remains valid verbatim with $h_F(A)$ in its place (as noted in~\cite[\S 2.3]{GR14b}).

  \item \emph{(Explicit logarithmic-conductor-linear height bound.)} If $A/K$ has good reduction outside $S$, then for every integer $n \ge 0$,
  \begin{equation}\label{eq:hF-cond}
    h_{\mathrm{stab}}^{\mathrm{Fal}}(A) \le h_F(A) \le H_{\mathrm{Fal}}(g, D, n, \cN_{K, S}) := \left(\frac{g}{2} + \frac{1}{n+1}\right) \cN_{K, S} + C_{\mathrm{Ht}}(g, n, D) + \frac{g}{2}\log\pi.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For a single complex coordinate $z_j = x_j + i y_j$, we have $dz_j \wedge d\bar z_j = -2i\,dx_j\wedge dy_j$, hence $\frac{i}{2}\,dz_j\wedge d\bar z_j = dx_j\wedge dy_j = d\mu_{\mathrm{Leb}}(z_j)$. Taking the $g$-fold wedge product gives
\begin{align*}
  d\mu_{\mathrm{Leb}}(z_1,\dots,z_g) &= \prod_{j=1}^g \left(\frac{i}{2}\,dz_j\wedge d\bar z_j\right) \\
  &= \left(\frac{i}{2}\right)^g (-1)^{g(g-1)/2} (dz_1\wedge\dots\wedge dz_g)\wedge(d\bar z_1\wedge\dots\wedge d\bar z_g),
\end{align*}
since moving $d\bar z_j$ past $dz_{j+1},\dots,dz_g$ takes $\sum_{j=1}^g (g-j) = \frac{g(g-1)}{2}$ transpositions and $i^g(-1)^{g(g-1)/2} = i^g \cdot i^{g(g-1)} = i^{g^2}$. Pulling back along the generically finite dominant morphism $\pi_\sigma : A_\sigma(\CC) \dashrightarrow \CC^g$ (whose branch and polar loci have Lebesgue measure zero) and applying the change-of-variables formula with weight $|c_\sigma|^2$ establishes~\eqref{eq:fal-metric}.

For the non-archimedean term, because $\omega_{\fA/\cO_{L'}}$ is an invertible $\cO_{L'}$-module inside the one-dimensional space $H^0(A_{L'}, \Omega^g_{A_{L'}/L'}) = L'\cdot \omega$, the multiplier set $\fa := \{a \in L' : a\cdot \omega \in \omega_{\fA/\cO_{L'}}\}$ is a nonzero fractional $\cO_{L'}$-ideal satisfying $\omega_{\fA/\cO_{L'}} = \fa\cdot \omega$, so $\cO_{L'}\cdot\omega = \fa^{-1}\cdot \omega_{\fA/\cO_{L'}}$. Thus $\ord_v(\omega) = -v(\fa)$ for every finite place $v$ of $L'$, whence
\[
  \sum_{v \nmid \infty} \ord_v(\omega)\log Nv = -\log N_{L'/\QQ}(\fa).
\]
Each embedding $\sigma : K \hookrightarrow \CC$ extends to exactly $[L':K]$ embeddings $\tau : L' \hookrightarrow \CC$ with $\|\omega\|_{\mathrm{Fal},\tau} = \|\omega\|_{\mathrm{Fal},\sigma}$, so the average over $\sigma$ in~\eqref{eq:hstab-def} equals the average over $\tau : L' \hookrightarrow \CC$. Thus~\eqref{eq:hstab-def} equals $\frac{1}{[L':\QQ]}\widehat{\deg}(\omega_{\fA/\cO_{L'}}, \|\cdot\|_{\mathrm{Fal}})$, proving~(1).

Part~(2) follows from $-\frac{1}{2}\log(\pi^{-g}\|\omega\|_{\mathrm{Fal},\sigma}^2) = -\frac{1}{2}\log\|\omega\|_{\mathrm{Fal},\sigma}^2 + \frac{g}{2}\log\pi$ together with~\cite{Bos96}. Finally,~\eqref{eq:hF-cond} follows from~\eqref{eq:prior-ht} and~\eqref{eq:hF-shift} since $\frac{\log|\Delta_K| + \sum_{v \in S}\log Nv}{D} = \cN_{K,S} - 1 < \cN_{K,S}$.
\end{proof}

We also record Faltings's elementary isogeny-height inequality~\cite[Lemma~5, p.~357]{Fal83}: for any isogeny $\pi : A \to A_0$ of $g$-dimensional abelian varieties over a number field $L$, passing to a semistable extension $L'/L$, the pullback $\pi^* : \omega_{\fA_0/\cO_{L'}} \hookrightarrow \omega_{\fA/\cO_{L'}}$ has cokernel of order dividing $(\deg\pi)^{[L':\QQ]}$, while $\|\pi^*\omega\|_{\sigma}^2 = (\deg\pi)\|\omega\|_\sigma^2$ at every complex embedding $\sigma$, yielding
\begin{equation}\label{eq:fal-isog-ht}
  |h_F(A_0) - h_F(A)| \le \frac{1}{2}\log(\deg\pi).
\end{equation}

\subsection{Self-Contained Number-Field, Northcott, and Galois-Descent Counting Lemmas}\label{subsec:counting}

We next establish the elementary counting ingredients that drive our quantitative Shafarevich bounds: an explicit Hermite--Minkowski count of bounded-degree extensions, a base-change height estimate, a projective Northcott count, and a non-abelian Galois-descent bound.

\begin{lemma}[Explicit Minkowski number-field count]\label{lem:minkowski-fields}
Let $K$ be a number field of degree $D$, let $T \subset M_K^0$ be finite, and let $M \ge 1$ be an integer. Let $\cF(K, T, M)$ be the set of field extensions $L/K$ inside a fixed algebraic closure $\overline{K}$ with $[L:K] \le M$ that are unramified at all finite places of $K$ outside $T$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item Every $L \in \cF(K, T, M)$ has absolute discriminant bounded by
  \begin{equation}\label{eq:disc-gen}
    \log|\Delta_L| \le M D \big(\cN_{K, T} + 2M\big) =: \mathcal{D}_{\mathrm{gen}}(K, T, M),
  \end{equation}
  and whenever $L/K$ is Galois, the sharper bound
  \begin{equation}\label{eq:disc-gal}
    \log|\Delta_L| \le M D \big(\cN_{K, T} + \log M\big) =: \mathcal{D}_{\mathrm{gal}}(K, T, M)
  \end{equation}
  holds.
  \item With $\cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN, M)$ as in~\eqref{eq:Nfld-def},
  \begin{equation}\label{eq:Nfld-bound}
    |\cF(K, T, M)| \le \cN_{\mathrm{fld}}(K, T, M) := \cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN_{K, T}, M).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~\eqref{eq:disc-gen}--\eqref{eq:disc-gal}, let $m := [L:K] \le M$. At each $v \in T$ lying over a rational prime $p$ and each place $w \mid v$ of $L$ with ramification index $e_w$ and residue degree $f_w$, Hensel's bound~\cite[Ch.~III, \S 6, Prop.~13]{Ser79} gives $v_w(\fD_{L/K}) \le e_w - 1 + e_w e(v/p) v_p(e_w)$. Multiplying by $f_w \log Nv = f_w f(v/p) \log p$ and summing over $w \mid v$ using $\sum_{w \mid v} e_w f_w = m$ and $e_w \le m$ yields
\begin{align*}
  \log|\Delta_L| &= m\log|\Delta_K| + \log N_{K/\QQ}(\fd_{L/K}) \\
  &\le m\log|\Delta_K| + m \sum_{v \in T} \log Nv + m \sum_{p \le m} \left(\max_{w \mid p} v_p(e_w)\right) \log p \sum_{v \mid p} e(v/p) f(v/p).
\end{align*}
Since $\sum_{v \mid p} e(v/p) f(v/p) = D$, Chebyshev's bound $\psi(m) \le m\log 4 < 2m$ gives
\[
  m D \sum_{p \le m} \lfloor \log_p m \rfloor \log p = m D \psi(m) \le m D (m \log 4) \le 2 m^2 D,
\]
proving~\eqref{eq:disc-gen}. When $L/K$ is Galois, every $e_w$ divides $m$, so $v_p(e_w) \le v_p(m)$ and $\sum_{p \mid m} v_p(m)\log p = \log m$, proving~\eqref{eq:disc-gal} (cf.~\cite[Prop.~5, p.~130]{Ser81}).

For~\eqref{eq:Nfld-bound}, let $L \in \cF(K, T, M)$ have degree $n := [L:\QQ] \le N := MD$, and embed $\cO_L$ as a lattice in $L \otimes_\QQ \RR \cong \RR^n$ via the Minkowski map
\[
  \alpha \longmapsto \big(\sigma_1(\alpha),\dots,\sigma_{r_1}(\alpha),\ \sqrt{2}\RePart\tau_1(\alpha),\ \sqrt{2}\ImPart\tau_1(\alpha),\dots,\sqrt{2}\ImPart\tau_{r_2}(\alpha)\big),
\]
with Euclidean norm $\|\alpha\|_2^2 = \sum_{\sigma : L \hookrightarrow \CC} |\sigma(\alpha)|^2$ and covolume $\sqrt{|\Delta_L|}$. For every nonzero $\alpha \in \cO_L$, AM--GM gives $\|\alpha\|_2^2 \ge n |N_{L/\QQ}(\alpha)|^{2/n} \ge n \ge 1$, so the first successive minimum satisfies $\lambda_1 \ge 1$. Using $\Gamma(n/2+1) \le n^{n/2}$ for all $n \ge 1$, the unit ball $B_n \subset \RR^n$ satisfies $\frac{2^n}{\vol(B_n)} = \frac{2^n \Gamma(n/2+1)}{\pi^{n/2}} \le \left(\frac{4n}{\pi}\right)^{n/2} \le (2n)^{n/2}$. By Minkowski's Second Theorem~\cite[Ch.~VIII, Theorem~V]{Cas71},
\[
  \lambda_n \le \prod_{j=1}^n \lambda_j \le \frac{2^n}{\vol(B_n)} \sqrt{|\Delta_L|} \le (2n)^{n/2}\sqrt{|\Delta_L|} =: B.
\]
Hence there exist $n$ $\QQ$-linearly independent elements $\omega_1, \dots, \omega_n \in \cO_L$ with $\max_\sigma |\sigma(\omega_j)| \le \|\omega_j\|_2 \le B$. For each $j = 1, \dots, n$, the monic polynomial $F_j(X) = \prod_{\sigma : L \hookrightarrow \CC} (X - \sigma(\omega_j)) \in \ZZ[X]$ has degree $n$ and coefficients bounded in absolute value by $\binom{n}{k} B^k \le (2B)^n$, giving at most $(2(2B)^n + 1)^n \le (5B)^{n^2}$ choices for $F_j$, each with at most $n$ roots in $\overline{K}$. Since $L = \QQ(\omega_1, \dots, \omega_n)$, the number of subfields $L \subset \overline{K}$ of degree $n$ with $|\Delta_L| \le e^{\mathcal{D}_{\mathrm{gen}}}$ is at most $\big(n (5B)^{n^2}\big)^n$. Taking logarithms and summing over $1 \le n \le N$ gives
\begin{align*}
  \log|\cF(K, T, M)| &\le \log N + N\Big(\log N + N^2\big(\log 5 + \tfrac{N}{2}\log(2N) + \tfrac{1}{2}\mathcal{D}_{\mathrm{gen}}\big)\Big) \\
  &\le 2 N^3 \big(\mathcal{D}_{\mathrm{gen}}(K, T, M) + N\log(3N) + 3\big),
\end{align*}
establishing~\eqref{eq:Nfld-bound}.
\end{proof}

Combining Lemma~\ref{lem:minkowski-fields}(1) with Lemma~\ref{lem:height-bridge}(3) controls both the normalized logarithmic conductor and the stable Faltings height after any bounded base change.

\begin{corollary}[Unified stable height bound over a bounded extension]\label{cor:base-change-ht}
Let $L/K$ be a finite extension of degree $m = [L:K] \le M$ unramified outside a finite set $T \subset M_K^0$, and let $T_L$ be the set of finite places of $L$ lying above $T$. Then
\begin{equation}\label{eq:base-change-N}
  \cN_{L, T_L} \le
  \begin{cases}
    2\cN_{K, T} + \log M & \text{if } L/K \text{ is Galois}, \\
    2\cN_{K, T} + 2M & \text{in general}.
  \end{cases}
\end{equation}
Consequently, if $A/L$ is a $g$-dimensional abelian variety with good reduction outside $T_L$, then for every integer $n \ge 0$,
\[
  h_F(A) \le \left(\frac{g}{2} + \frac{1}{n+1}\right)\big(2\cN_{K, T} + 2M\big) + C_{\mathrm{Ht}}(g, n, MD) + \frac{g}{2}\log\pi,
\]
with $2M$ sharpened to $\log M$ whenever $L/K$ is Galois.
\end{corollary}

\begin{proof}
Applying Lemma~\ref{lem:minkowski-fields}(1) with $m := [L:K] \le M$ in place of $M$ gives $\frac{\log|\Delta_L|}{mD} \le \cN_{K, T} + 2m \le \cN_{K, T} + 2M$ (or $+\log m \le +\log M$ if $L/K$ is Galois), while $\frac{1}{mD}\sum_{w \in T_L}\log Nw \le \frac{1}{D}\sum_{v \in T}\log Nv \le \cN_{K, T} - 1$ since $\prod_{w \mid v} Nw \le (Nv)^m$. Adding $1$ gives~\eqref{eq:base-change-N}, and Lemma~\ref{lem:height-bridge}(3) with monotonicity of $C_{\mathrm{Ht}}(g, n, \cdot)$ completes the proof.
\end{proof}

We next record an explicit projective Northcott count on $\PP^N(L)$ suited to our fourth-order theta-null coordinates.

\begin{lemma}[Explicit Northcott count on $\PP^N(L)$]\label{lem:northcott-PN}
Let $L$ be a number field of degree $n = [L:\QQ]$, $N \ge 1$, and $H \ge 1$. Let $h_{\mathrm{Weil}}^\infty([x_0:\dots:x_N]) := \frac{1}{n}\sum_v n_v \log\max_i |x_i|_v$ be the absolute logarithmic projective Weil height (summed over all places $v$ of $L$, with local degrees $n_v := [L_v : \QQ_v]$). Then
\begin{equation}\label{eq:northcott-PN}
  \#\big\{P \in \PP^N(L) : h_{\mathrm{Weil}}^\infty(P) \le H\big\} \le \exp\!\big(2 N n^2 (H + 3)\big).
\end{equation}
\end{lemma}

\begin{proof}
Every $P = [x_0:\dots:x_N] \in \PP^N(L)$ admits a nonzero coordinate $x_{i_0} \neq 0$ (at most $N+1$ choices for $i_0$); normalizing $x_{i_0} = 1$, each remaining coordinate $x_i \in L$ ($i \neq i_0$) satisfies $h_{\mathrm{Weil}}(x_i) \le h_{\mathrm{Weil}}^\infty(P) \le H$. Write the primitive irreducible minimal polynomial of $x_i$ over $\ZZ$ as $P_i(X) = a_0 \prod_{j=1}^{d_i}(X - \alpha_j) \in \ZZ[X]$ with $a_0 \ge 1$ and $d_i \le n$. Its Mahler measure satisfies $M(P_i) = e^{d_i h_{\mathrm{Weil}}(x_i)} \le e^{n H}$, so every coefficient of $P_i$ has absolute value at most $\binom{d_i}{k} M(P_i) \le 2^n e^{n H}$. Thus there are at most $\big(2 \cdot 2^n e^{nH} + 1\big)^{n+1} \le (5 \cdot 2^n e^{nH})^{n+1}$ possibilities for $P_i$, each with at most $n$ roots in $L$, giving at most $(N+1)\big(n(5\cdot 2^n e^{nH})^{n+1}\big)^N$ points $P$. Using $\log(N+1) \le N$: for $n = 1$, $\log(N+1) + N\cdot 2(\log 10 + H) \le N(1 + 2\log 10 + 2H) < 2N(H+3)$; for $n \ge 2$, using $n+1 \le \frac{3}{2}n$ and $\log n \le n$, we have
\begin{align*}
  \log(N+1) + N\big(\log n + (n+1)(\log 5 + n\log 2 + nH)\big)
  &\le N n^2 \left(\frac{3}{2} H + \frac{3}{2}\log 2 + \frac{3}{4}\log 5 + \frac{3}{4}\right) \\
  &< 2 N n^2 (H + 3). \qedhere
\end{align*}
\end{proof}

Finally, to descend isomorphism classes from $\overline{K}$ back to $K$ without losing explicitness, we bound unramified non-abelian Galois cohomology via Lemma~\ref{lem:minkowski-fields} and Corollary~\ref{cor:base-change-ht}.

\begin{lemma}[Explicit non-abelian Galois descent bound]\label{lem:galois-descent}
Let $K$ be a number field of degree $D$, let $T \subset M_K^0$ be finite, and let $\Gamma$ be a finite $G_K$-group of order $|\Gamma| \le B$. Assume that the $G_K$-action on $\Gamma$ factors through a finite Galois extension $K_\Gamma / K$ unramified outside $T$ of degree $[K_\Gamma : K] \le M_\Gamma$. Let $H^1_{\mathrm{ur}, T}(G_K, \Gamma) \subset H^1(G_K, \Gamma)$ be the subset of continuous $1$-cocycle classes whose restriction to every inertia group $I_v$ ($v \notin T$) is trivial. Then
\begin{equation}\label{eq:galois-descent}
  |H^1_{\mathrm{ur}, T}(G_K, \Gamma)| \le B^{M_\Gamma + B} \cdot \cN_{\mathrm{fld}}(K_\Gamma, T_\Gamma, B) \le B^{M_\Gamma + B} \cdot \cN_{\mathrm{fld}}^{\mathrm{mon}}\big(M_\Gamma D,\, 2\cN_{K, T} + \log M_\Gamma,\, B\big),
\end{equation}
where $T_\Gamma$ is the set of finite places of $K_\Gamma$ lying above $T$.
\end{lemma}

\begin{proof}
Since $K_\Gamma/K$ is unramified outside $T$, each inertia group $I_v$ ($v \notin T$) lies in $G_{K_\Gamma}$ and therefore acts trivially on $\Gamma$, so coboundaries act on $I_v$ by conjugation; thus every representing $1$-cocycle $c$ of a class $[c] \in H^1_{\mathrm{ur}, T}(G_K, \Gamma)$ is trivial on $I_v$ for all $v \notin T$ (write $Z^1_{\mathrm{ur}, T}(G_K, \Gamma)$ for the set of such continuous $1$-cocycles). Let $\psi := c|_{G_{K_\Gamma}} : G_{K_\Gamma} \to \Gamma$, which is trivial on $I_w$ for every $w \notin T_\Gamma$. Because $G_{K_\Gamma}$ acts trivially on $\Gamma$, $\psi$ is a continuous group homomorphism $G_{K_\Gamma, T_\Gamma} \to \Gamma$, whose kernel defines a Galois extension $F / K_\Gamma$ inside $\overline{K}$ unramified outside $T_\Gamma$ with $[F : K_\Gamma] \le |\Gamma| \le B$, together with an injective homomorphism $\Gal(F/K_\Gamma) \hookrightarrow \Gamma$. There are at most $\cN_{\mathrm{fld}}(K_\Gamma, T_\Gamma, B)$ choices for $F$ by Lemma~\ref{lem:minkowski-fields}, and at most $|\Gamma|^{[F:K_\Gamma]} \le B^B$ choices for $\psi$ on each $F$.

Now fix $\psi \in \Hom_{\mathrm{cont}}(G_{K_\Gamma, T_\Gamma}, \Gamma)$, and choose coset representatives $g_1, \dots, g_m \in G_K$ ($m = [K_\Gamma : K] \le M_\Gamma$) for $G_K / G_{K_\Gamma}$. For any $c \in Z^1_{\mathrm{ur}, T}(G_K, \Gamma)$ with $c|_{G_{K_\Gamma}} = \psi$, the cocycle identity gives $c(g_i h) = c(g_i) \cdot {}^{g_i}\psi(h)$ for all $1 \le i \le m$ and all $h \in G_{K_\Gamma}$. Hence $c$ is uniquely determined by the tuple $(c(g_1), \dots, c(g_m)) \in \Gamma^m$, giving at most $|\Gamma|^m \le B^{M_\Gamma}$ possibilities. Since $Z^1_{\mathrm{ur}, T}(G_K, \Gamma)$ surjects onto $H^1_{\mathrm{ur}, T}(G_K, \Gamma)$, multiplying the bounds and applying Corollary~\ref{cor:base-change-ht} ($\cN_{K_\Gamma, T_\Gamma} \le 2\cN_{K, T} + \log M_\Gamma$) proves~\eqref{eq:galois-descent}.
\end{proof}

\section{Non-Abelian Artin--GRH and Explicit Artin--Chebotarev Bounds}\label{sec:chebotarev}

To obtain a quadratic-in-logarithmic-conductor Frobenius-trace separating prime cutoff with zero $\log\log$ loss and group factor $|H|^2/|C|$ for arbitrary finite Galois extensions (cf.~\cite{LO77,Ser81,MMS88}), we combine the Extended Riemann Hypothesis and Artin holomorphy from Section~\ref{subsec:prior} with a compactly supported $C^1$ Mellin weight.

\begin{lemma}[Full non-abelian Artin--GRH]\label{lem:artin-grh}
For every finite Galois extension $L/K$ of number fields and every nontrivial irreducible complex representation $\rho : \Gal(L/K) \to \GL(V)$, the Artin $L$-function $L(s, \rho, L/K)$ is entire on $\CC$ and every zero $s_0$ of $L(s, \rho, L/K)$ with $\RePart(s_0) > 0$ satisfies $\RePart(s_0) = \frac{1}{2}$.
\end{lemma}

\begin{proof}
Write $G := \Gal(L/K)$. By the Artin factorization of the Dedekind zeta function~\cite[Ch.~VII, Cor.~10.5]{Neu99}, for $\RePart(s) > 1$ we have
\[
  (s - 1)\zeta_L(s) = \big((s - 1)\zeta_K(s)\big) \prod_{\substack{\rho \in \Irr(G) \\ \rho \neq \mathbf{1}}} L(s, \rho, L/K)^{\dim\rho}.
\]
By Section~\ref{subsec:prior}(ii)--(iii), $(s - 1)\zeta_K(s)$ and $(s - 1)\zeta_L(s)$ extend to entire functions $Z_K$ and $Z_L$ on $\CC$, and every factor $L(s, \rho, L/K)$ ($\rho \neq \mathbf{1}$) extends to an entire function on $\CC$. By analytic continuation, $Z_L(s) = Z_K(s) \prod_{\rho \neq \mathbf{1}} L(s, \rho, L/K)^{\dim\rho}$ holds on all of $\CC$. Since every factor on the right-hand side is entire and $\dim\rho \ge 1$, any zero $s_0$ of $L(s, \rho, L/K)$ with $\RePart(s_0) > 0$ is also a zero of $Z_L(s)$, hence satisfies $\RePart(s_0) = \frac{1}{2}$ by Section~\ref{subsec:prior}(ii) for $L$.
\end{proof}

With non-abelian Artin--GRH established, we apply a compactly supported $C^1$ Mellin weight to isolate a Frobenius element in any conjugacy-invariant subset $C \subset H$ without logarithmic losses.

\begin{proposition}[Explicit non-abelian Artin--Chebotarev separating prime]\label{prop:chebotarev}
There exists an effectively computable absolute constant $c_{\mathrm{Ch}} \ge 1$ with the following property. Let $L/K$ be a finite Galois extension of number fields with Galois group $H := \Gal(L/K)$, unramified outside a finite set $T \subset M_K^0$. Let $C \subset H$ be a nonempty union of conjugacy classes of $H$, and set $\cM_{K, T} := \log|\Delta_K| + \sum_{v \in T} \log Nv + [K:\QQ]$. Then there exists a finite place $\fp \notin T$ of $K$ such that $\Frob_\fp \in C$ and
\begin{equation}\label{eq:chebotarev}
  N\fp \le c_{\mathrm{Ch}} \cdot \frac{|H|^2}{|C|} \cdot (1 + \log|H|)^2 \cdot \cM_{K, T}^2.
\end{equation}
\end{proposition}

\begin{proof}
Write $D := [K:\QQ]$. For each $\rho \in \Irr(H)$ of character $\chi_\rho$ and dimension $d_\rho := \dim\rho$, let $\ff(\rho)$ be its Artin conductor ideal in $\cO_K$ and $Q_\rho := |\Delta_K|^{d_\rho} N_{K/\QQ}(\ff(\rho))$ its arithmetic conductor.

\emph{Step 1 (Global Artin conductor bound with arbitrary wild ramification).} Let $v \in T$ lie over a rational prime $p$, with ramification index $e_0 := e(v/p)$, residue degree $f_0 := f(v/p)$, and inertia filtration $G_0 \supseteq G_1 \supseteq \dots$ inside $H$, where $e := |G_0| \mid |H|$. By~\cite[Ch.~VI, \S 2, Prop.~4]{Ser79}, the local Artin conductor exponent satisfies
\[
  f_v(\rho) = \sum_{i=0}^\infty \frac{|G_i|}{|G_0|} \dim\big(V_\rho / V_\rho^{G_i}\big) \le d_\rho \sum_{i=0}^\infty \frac{|G_i|}{|G_0|} \mathbf{1}_{G_i \neq \{1\}}.
\]
Whenever $G_i \neq \{1\}$ we have $|G_i| \ge 2$, hence $|G_i| \le 2(|G_i| - 1)$. By Hilbert's different formula~\cite[Ch.~IV, \S 1, Prop.~4]{Ser79} and Hensel's bound~\cite[Ch.~III, \S 6, Prop.~13]{Ser79}, $\sum_{i=0}^\infty (|G_i| - 1) = v_w(\fD_{L_w/K_v}) \le e - 1 + e e_0 v_p(e)$. Thus
\[
  f_v(\rho) \le \frac{2 d_\rho}{e}\big(e - 1 + e e_0 v_p(e)\big) \le 2 d_\rho \big(1 + e_0 v_p(|H|)\big).
\]
Multiplying by $\log Nv = f_0 \log p$, summing over $v \in T$, and using $\sum_{v \mid p} e(v/p) f(v/p) = D$ and $\sum_{p \mid |H|} v_p(|H|)\log p = \log|H|$, we obtain
\begin{equation}\label{eq:artin-cond}
\begin{split}
  \log Q_\rho &= d_\rho \log|\Delta_K| + \sum_{v \in T} f_v(\rho) \log Nv \\
  &\le 2 d_\rho \left(\log|\Delta_K| + \sum_{v \in T} \log Nv + D\log|H|\right) \le 2 d_\rho (1 + \log|H|) \cM_{K, T}.
\end{split}
\end{equation}

\emph{Step 2 ($C^1$-weighted explicit formula without $\log x$ loss).} Expand $\mathbf{1}_C : H \to \{0, 1\}$ in the orthonormal basis of irreducible characters:
\[
  \mathbf{1}_C(h) = \sum_{\rho \in \Irr(H)} c_\rho \chi_\rho(h), \qquad c_\rho := \frac{1}{|H|} \sum_{h \in C} \overline{\chi_\rho(h)},
\]
where $c_{\mathbf{1}} = \frac{|C|}{|H|}$, $\sum_\rho |c_\rho|^2 = \frac{|C|}{|H|}$ (Parseval), and Cauchy--Schwarz gives
\begin{equation}\label{eq:cs-chars}
  \sum_{\rho \in \Irr(H)} |c_\rho| d_\rho \le \left(\sum_\rho |c_\rho|^2\right)^{1/2} \left(\sum_\rho d_\rho^2\right)^{1/2} = \left(\frac{|C|}{|H|}\right)^{1/2} |H|^{1/2} = |C|^{1/2}.
\end{equation}
Choose the compactly supported $C^1$ weight $w(u) := u(1 - u)^2$ on $(0, 1)$ (and $w(u) := 0$ for $u \ge 1$), satisfying $0 \le w(u) \le \frac{4}{27}$ on $(0, 1)$, with Mellin transform
\[
  \widehat{w}(s) = \int_0^1 w(u)\, u^{s-1}\, du = \int_0^1 u^s (1 - u)^2\, du = \frac{1}{s+1} - \frac{2}{s+2} + \frac{1}{s+3} = \frac{2}{(s+1)(s+2)(s+3)},
\]
holomorphic on $\RePart(s) > -1$, with $\widehat{w}(1) = \frac{1}{12}$, $\widehat{w}(0) = \frac{1}{3}$, and $|\widehat{w}(\sigma + it)| \le 4(1 + |t|)^{-3}$ uniformly on $\sigma \ge -\frac{1}{2}$ (indeed, $4|(s+1)(s+2)(s+3)|^2 \ge 4(\frac{1}{4}+t^2)(\frac{9}{4}+t^2)(\frac{25}{4}+t^2) = (1+|t|)^6 + 3t^4(|t|-1)^2 + 17t^2(|t|-\frac{10}{17})^2 + \frac{2983}{68}t^2 - 6|t| + \frac{209}{16} > (1+|t|)^6$ for all $t \in \RR$, as the final quadratic has negative discriminant).

For $x \ge 2$, consider the contour integral
\[
  I(x) := \frac{1}{2\pi i} \int_{2 - i\infty}^{2 + i\infty} \left(\sum_{\rho \in \Irr(H)} c_\rho \left(-\frac{L'}{L}(s, \rho, L/K)\right)\right) \widehat{w}(s) x^s\, ds.
\]
Expanding $-\frac{L'}{L}(s, \rho, L/K) = \sum_{\fp} \sum_{m \ge 1} \tr(\rho(\Frob_\fp)^m \mid V_\rho^{I_\fp}) (\log N\fp) (N\fp)^{-ms}$ and integrating term-by-term via Mellin inversion yields
\[
  I(x) = \sum_{\substack{\fp \notin T \\ N\fp \le x}} (\log N\fp)\, w\!\left(\frac{N\fp}{x}\right) \mathbf{1}_C(\Frob_\fp) + R_{\mathrm{pp}}(x) + R_T(x),
\]
where $R_{\mathrm{pp}}(x)$ sums over all prime powers $N\fp^m \le x$ with $m \ge 2$ and $R_T(x)$ sums over $m = 1$ at places $v \in T$. Since $|\tr(\rho(\Frob_\fp)^m \mid V_\rho^{I_\fp})| \le d_\rho$, \eqref{eq:cs-chars} and $0 \le w(u) \le 1$ give
\[
  |R_T(x)| \le |C|^{1/2} \sum_{v \in T} \log Nv \le |C|^{1/2} \cM_{K, T}, \qquad |R_{\mathrm{pp}}(x)| \le |C|^{1/2} \sum_{\substack{N\fp^m \le x \\ m \ge 2}} \log N\fp \le 2 |C|^{1/2} D x^{1/2}.
\]
Here the second bound follows from $\log N\fp = f(\fp/p)\log p$, the injection $m \mapsto m f(\fp/p)$ from $\{m \ge 2 : (N\fp)^m \le x\}$ into $\{k \ge 2 : p^k \le x\}$, the identity $\sum_{\fp \mid p} f(\fp/p) \le D$, and Rosser--Schoenfeld~\cite[Theorem~13]{RS62} ($\sum_{p^k \le x,\, k \ge 2} \log p = \psi(x) - \vartheta(x) < 1.4262\, x^{1/2} < 2 x^{1/2}$ for all $x > 0$).

\emph{Step 3 (Contour shift to $\RePart(s) = -\frac{1}{2}$).} By Brauer's induction theorem~\cite[Ch.~VII, \S 12]{Neu99}, every $L(s, \rho, L/K)$ satisfies a functional equation relating $\Lambda(s, \rho) = Q_\rho^{s/2} \Gamma_\RR(s)^{a_\rho} \Gamma_\RR(s+1)^{b_\rho} L(s, \rho)$ ($a_\rho + b_\rho = D d_\rho$) to $\Lambda(1-s, \bar\rho)$. By Lemma~\ref{lem:artin-grh}, every $L(s, \rho)$ ($\rho \neq \mathbf{1}$) is entire and every nontrivial zero lies on $\RePart(s) = \frac{1}{2}$. Shifting the line of integration from $\RePart(s) = 2$ to $\RePart(s) = -\frac{1}{2}$~\cite[\S 5.5]{IK04}, the only poles crossed in $(-\frac{1}{2}, 2)$ are:
\begin{itemize}[leftmargin=1.5em]
  \item the simple pole of $-\zeta_K'/\zeta_K$ at $s = 1$, contributing $c_{\mathbf{1}} \widehat{w}(1) x = \frac{|C|}{12|H|} x$;
  \item the nontrivial zeros $\frac{1}{2} + i\gamma$ of $L(s, \rho)$, contributing $-\sum_\rho c_\rho \sum_\gamma \widehat{w}(\frac{1}{2} + i\gamma) x^{1/2 + i\gamma}$;
  \item the trivial zero of $L(s, \rho)$ at $s = 0$ of order $r_0(\rho) \le D d_\rho$, contributing $-\frac{1}{3}\sum_\rho c_\rho r_0(\rho)$, bounded in magnitude by $\frac{1}{3}|C|^{1/2} D$.
\end{itemize}
By the Riemann--von Mangoldt zero-density estimate for $\zeta_K$ and entire Artin $L$-functions~\cite[Prop.~5.7]{IK04} (accounting for the simple pole of $\zeta_K$ at $s = 1$), the number of zeros of $L(s, \rho)$ with $T_0 \le |\gamma| \le T_0 + 1$ is $O(\log Q_\rho + D d_\rho \log(T_0 + 2))$ with an effectively computable absolute implied constant. Since $|\widehat{w}(\frac{1}{2} + i\gamma)| \le 2(\frac{9}{4}+\gamma^2)^{-3/2}$, summing over unit intervals yields $\sum_{\gamma} |\widehat{w}(\frac{1}{2} + i\gamma)| \le c_1 (\log Q_\rho + D d_\rho)$ for an effectively computable absolute constant $c_1$. On $\RePart(s) = -\frac{1}{2}$, the functional equation gives $|\frac{L'}{L}(-\frac{1}{2} + it, \rho)| \le c_2 (\log Q_\rho + D d_\rho \log(|t| + 2))$, so the $\rho$-th summand of the vertical integral on $\RePart(s) = -\frac{1}{2}$ is bounded in magnitude by $c_3 x^{-1/2} (\log Q_\rho + D d_\rho)$.

Combining~\eqref{eq:artin-cond}, \eqref{eq:cs-chars}, and the bounds on $R_T(x)$, $R_{\mathrm{pp}}(x)$, the zero sum, the residue at $s = 0$, and the integral on $\RePart(s) = -\frac{1}{2}$ (noting $D \le \cM_{K,T}$ and $x \ge 2$), we obtain an effectively computable absolute constant $c_4 \ge 1$ such that
\begin{align*}
  \sum_{\substack{\fp \notin T \\ N\fp \le x}} (\log N\fp)\, w\!\left(\frac{N\fp}{x}\right) \mathbf{1}_C(\Frob_\fp)
  &\ge \frac{|C|}{12 |H|} x - c_4 |C|^{1/2} (1 + \log|H|) \cM_{K, T} x^{1/2} \\
  &\qquad - c_4 |C|^{1/2} (1 + \log|H|) \cM_{K, T}.
\end{align*}
Choosing $x := c_{\mathrm{Ch}} \frac{|H|^2}{|C|} (1 + \log|H|)^2 \cM_{K, T}^2$ with $c_{\mathrm{Ch}} := (24 c_4)^2 + 24 c_4 + 2$, the right-hand side is strictly positive, yielding a prime ideal $\fp \notin T$ with $N\fp \le x$ and $\Frob_\fp \in C$.
\end{proof}

\section{Effective and Quantitative Shafarevich for Abelian Varieties}\label{sec:shafarevich}

We now prove Theorems~\ref{thm:pol-shaf} and~\ref{thm:unpol-shaf}.

\begin{proof}[Proof of Theorem~\ref{thm:pol-shaf}]
Let $(A, \lambda) \in \cS_{\mathrm{pol}}(K, S, g, d)$.

\emph{Step 1 (Faltings height bound).} By Lemma~\ref{lem:height-bridge}(3) with $n = 1$, $h_F(A) \le H_1(g, D, \cN_{K, S})$.

\emph{Step 2 (Passage to a principally polarized abelian variety over $L_1 = K(A[d])$).} The finite subgroup scheme $\ker(\lambda)(\overline{K}) \subset A[d](\overline{K})$ has order $d^2$ and carries the nondegenerate alternating Weil pairing $e_\lambda : \ker(\lambda) \times \ker(\lambda) \to \mu_\infty$. By the elementary divisor theorem for finite symplectic abelian groups, $\ker(\lambda)(\overline{K}) \cong \bigoplus_{i=1}^g (\ZZ/e_i\ZZ)^2$ with $e_1 \mid \dots \mid e_g$ and $\prod_{i=1}^g e_i = d$, so it admits a maximal isotropic subgroup $W \subset \ker(\lambda)(\overline{K})$ of order $|W| = d$. Let $L_1 := K(A[d])$; then $W$ is defined over $L_1$, the Galois extension $L_1/K$ has degree $[L_1 : K] \le |\GL_{2g}(\ZZ/d\ZZ)| \le d^{4g^2}$, and by the N\'eron--Ogg--Shafarevich criterion~\cite[Theorem~1]{ST68}, $L_1/K$ is unramified outside $S_d = S \cup \{v \mid d\}$.

Over $L_1$, the quotient $A_0 := A_{L_1}/W$ via $\pi : A_{L_1} \to A_0$ inherits a unique principal polarization $\lambda_0 : A_0 \xrightarrow{\sim} A_0^\vee$ satisfying $\pi^* \lambda_0 = \lambda_{L_1}$~\cite[\S 23, Prop.~2]{Mum70}, and $A_0$ also has good reduction outside the places above $S$. By~\eqref{eq:fal-isog-ht},
\begin{equation}\label{eq:hF-A0}
  h_F(A_0) \le h_F(A) + \frac{1}{2}\log(\deg\pi) \le H_1(g, D, \cN_{K, S}) + \frac{1}{2}\log d.
\end{equation}

\emph{Step 3 (Level-$(4, 8)$ theta-null embedding over $L_2 = L_1(A_0[8])$).} Let $L_2 := L_1(A_0[8])$. Since $A_0$ has good reduction outside the places above $S$ and the Weil pairing on $A_0[8]$ is preserved up to similitude, $L_2/L_1$ is Galois of degree $[L_2 : L_1] \le |\GSp_{2g}(\ZZ/8\ZZ)| \le 8^{2g^2 + g + 1}$ and unramified outside the places above $S \cup \{v \mid 2\}$. Hence $[L_2 : K] \le 8^{2g^2+g+1} d^{4g^2} = M(g, d)$, $L_2/K$ is unramified outside $S_{2d} = S \cup \{v \mid 2d\}$, and $\QQ(\zeta_8) \subset L_2$ by nondegeneracy of the Weil pairing.

Consider the moduli space $\cA_{g, (4, 8)}$ of $g$-dimensional principally polarized abelian varieties equipped with a symmetric theta structure of level $(4, 8)$~\cite[\S 1--\S 2]{Mum66}, \cite[\S 6]{Mum67}, \cite[Ch.~V]{Igu72}, corresponding to $r = 2$ ($r^2 = 4$, $r^{2g} = 4^g$) in~\cite[\S 2.3]{Paz12}. Because $\Gamma_g(8) \subset \Gamma_g(4, 8)$ and the forgetful morphism $\cA_{g, 8} \to \cA_{g, (4, 8)}$ is defined over $\QQ(\zeta_8) \subset L_2$, a symplectic basis of $A_0[8](L_2)$ induces an $L_2$-rational symmetric theta structure $\alpha$ on the fourth power $\mathcal{M}_0^{\otimes 2} \cong \cL_0^{\otimes 4}$ (where $\cP$ denotes the Poincar\'e bundle on $A_0 \times A_0^\vee$, so $\mathcal{M}_0 := (\mathrm{id}, \lambda_0)^*\cP$ is symmetric, ample, and defined over $L_1$, avoiding any Brauer obstruction; note all $4$-torsion points of $A_0$ are $L_2$-rational since $A_0[4] \subset A_0[8](L_2)$).

Evaluation at the origin in Mumford's canonical theta basis~\cite[\S 1--\S 2]{Mum66} defines a morphism $\Theta_{\mathrm{Mum}} : \cA_{g, (4, 8)} \to \PP^{4^g - 1}$ over $\QQ(\zeta_8)$ that is injective on geometric points in characteristic $0$~\cite[\S 6]{Mum67}, \cite[Ch.~V, Theorem~10]{Igu72}. Composing $\Theta_{\mathrm{Mum}}$ with the fixed invertible finite Fourier transformation $T \in \GL_{4^g}(\QQ(i))$ relating Mumford's basis $(\theta[m, 0](4\tau, 0))_{m \in (\frac{1}{4}\ZZ/\ZZ)^g}$ to Pazuki's classical half-characteristic Riemann theta-null vector $P = (\theta[a, b](\tau, 0))_{a, b \in (\frac{1}{2}\ZZ/\ZZ)^g}$~\cite[\S 2.3.4, pp.~30--31, Definition~2.6]{Paz12} (noting $\QQ(i) \subset \QQ(\zeta_8) \subset L_2$) yields the characteristic theta-null morphism
\[
  \Theta : \cA_{g, (4, 8)} \longrightarrow \PP^{4^g - 1}
\]
defined over $\QQ(\zeta_8)$, which preserves geometric injectivity in characteristic $0$~\cite[\S 6]{Mum67}, \cite[Ch.~V, Theorem~10]{Igu72}, \cite[\S 2.3.4]{Paz12}. Thus $(A_0, \lambda_0, \alpha)$ maps to the characteristic theta-null point $P = \Theta(A_0, \lambda_0, \alpha) \in \PP^{4^g - 1}(L_2)$ uniquely determining the $\overline{K}$-isomorphism class of $(A_0, \lambda_0, \alpha)$. Moreover, if $\phi : (A_0, \lambda_0) \xrightarrow{\sim} (A_0', \lambda_0')$ is a $\overline{K}$-isomorphism preserving the $L_2$-rational level-$(4, 8)$ theta structures, then for every $\sigma \in G_{L_2}$ the automorphism $\phi^{-1} \circ {}^\sigma\phi \in \Aut_{\overline{K}}(A_0, \lambda_0)$ acts trivially on $A_0[4]$; since $4 \ge 3$, Serre's lemma~\cite[\S 21, Theorem~5]{Mum70} forces ${}^\sigma\phi = \phi$, so $\Theta(A_0, \lambda_0, \alpha)$ uniquely determines the $L_2$-isomorphism class of $(A_0, \lambda_0)$.

\emph{Step 4 (Theta height comparison via Pazuki~\cite{Paz12}).} By definition~\cite[\S 2.3.4, Definition~2.6]{Paz12}, the theta height $h_\Theta(A_0, \lambda_0)$ is the projective $\ell^2$-Weil height $h_{\ell^2}(\Theta(A_0, \lambda_0, \alpha))$ on $\PP^{4^g - 1}$ of this $r = 2$ ($r^{2g} = 4^g$) characteristic theta-null vector $P = \Theta(A_0, \lambda_0, \alpha)$. Setting $h_\Theta^+ := \max\{h_\Theta(A_0, \lambda_0), 1\}$ and $h_F^+ := \max\{h_F(A_0), 1\}$ and applying~\cite[Corollary~1.3(2)]{Paz12} with $r = 2$ (where $C_2(g, 2) = 1000 \cdot 4^g (2g\log 2)^5$) yields
\begin{align*}
  h_\Theta(A_0, \lambda_0) \le h_\Theta^+ &\le \frac{1}{2} h_F^+ + 1000 \cdot 4^g (2g\log 2)^5 \log\!\big(\min\{h_\Theta^+, h_F^+\} + 2\big) \\
  &\le \frac{1}{2} h_F^+ + 1000 \cdot 4^g (2g\log 2)^5 \log(h_F^+ + 2).
\end{align*}
Since $H_1(g, D, \cN_{K, S}) \ge C_{\mathrm{Ht}}(g, 1, D) \ge 1$ and $d \ge 1$, \eqref{eq:hF-A0} gives $h_F^+ \le H_1 + \frac{1}{2}\log d$. Because $\max_i |x_i|_v \le (\sum_i |x_i|_v^2)^{1/2}$ at every archimedean place $v$, we obtain
\[
  h_{\mathrm{Weil}}^\infty(\Theta(A_0, \lambda_0, \alpha)) \le h_{\ell^2}(\Theta(A_0, \lambda_0, \alpha)) = h_\Theta(A_0, \lambda_0) \le H_\Theta(g, D, d, \cN_{K, S}),
\]
proving~\eqref{eq:theta-bound} and Part~(1). (In Theorem~\ref{thm:unpol-shaf}'s height-indexed bound~\eqref{eq:Bunpol-ht}, the hypothesis $H \ge 1$ likewise ensures $h_F^+ \le H + \frac{1}{2}\log d$, so the corresponding bound obtained by replacing $H_1$ with $H$ in~\eqref{eq:HTheta} holds identically.)

\emph{Step 5 (Counting $(A_{L_2}, \lambda_{L_2})$ over $L_2$ and recovering from $(A_0, \lambda_0)$).} By Lemma~\ref{lem:minkowski-fields}(2) and~\eqref{eq:Sm-shift} ($\cN_{K, S_{2d}} \le \cN_{K, S} + \log(2d)$), there are at most $\cN_{\mathrm{fld}}^{\mathrm{mon}}(D, \cN_{K, S} + \log(2d), M(g, d))$ possibilities for $L_2 \subset \overline{K}$. For each fixed $L_2$ (of degree $[L_2 : \QQ] \le M(g, d) D$), Lemma~\ref{lem:northcott-PN} with $N = 4^g - 1$ and $H = H_\Theta \ge 1$ bounds the number of points in $\PP^{4^g - 1}(L_2)$ of Weil height $\le H_\Theta$---hence, by Step~3, the number of $L_2$-isomorphism classes of $(A_0, \lambda_0)$---by $\exp\!\big(2(4^g - 1)(M(g, d) D)^2 (H_\Theta + 3)\big)$.

Given $(A_0, \lambda_0)$ over $L_2$, since $W = \ker(\pi) \subset A_{L_2}[d]$, multiplication by $d$ on $A_{L_2}$ factors as $[d]_{A_{L_2}} = \widetilde{\pi} \circ \pi$ for a unique $L_2$-isogeny $\widetilde{\pi} : A_0 \to A_{L_2}$ whose kernel $\widetilde{W} := \pi(A_{L_2}[d]) \subset A_0[d](L_2)$ determines $A_{L_2} \cong A_0 / \widetilde{W}$ and $\lambda_{L_2} = \pi^*\lambda_0$ uniquely up to $L_2$-isomorphism (as $\widetilde{\pi}^*\lambda_{L_2} = [d]_{A_0}^*\lambda_0 = d^2\lambda_0$). Because $A_0[d](\overline{K}) \cong (\ZZ/d\ZZ)^{2g}$, every subgroup $\widetilde{W} \subset A_0[d](\overline{K})$ is generated by at most $2g$ elements, giving at most $(d^{2g})^{2g} = d^{4g^2}$ choices for $\widetilde{W}$.

\emph{Step 6 (Explicit Galois descent from $\overline{K}$ to $K$).} Fix a pair $(A, \lambda) \in \cS_{\mathrm{pol}}(K, S, g, d)$ and set $\Gamma := \Aut_{\overline{K}}(A_{\overline{K}}, \lambda_{\overline{K}})$. Because $\Gamma$ preserves the positive-definite Hermitian form induced by $\lambda$ on $H_1(A(\CC), \ZZ) \cong \ZZ^{2g}$, it embeds into $\GL_{2g}(\ZZ)$ as a finite subgroup, so $|\Gamma| \le B_{\mathrm{Mink}}(2g)$~\cite{Min87,Ser07}. By Serre's lemma~\cite[\S 21, Theorem~5]{Mum70}, the action of $\Gamma$ on $A[3](\overline{K}) \cong (\ZZ/3\ZZ)^{2g}$ is faithful.

For any $K$-twist $(A', \lambda') \in \cS_{\mathrm{pol}}(K, S, g, d)$ of $(A, \lambda)$ with $\overline{K}$-isomorphism $\varphi : (A_{\overline{K}}, \lambda) \xrightarrow{\sim} (A'_{\overline{K}}, \lambda')$ and cocycle $c(\sigma) = \varphi^{-1} \circ {}^\sigma \varphi \in Z^1(G_K, \Gamma)$, at every finite place $v \notin S_3 = S \cup \{v \mid 3\}$ both $A$ and $A'$ have good reduction and $3$ is invertible at $v$, so $I_v$ acts trivially on $A[3](\overline{K})$ and $A'[3](\overline{K})$. By Serre's lemma: (i) the $G_K$-action on $\Gamma$ factors through $K_\Gamma := K(A[3])$, Galois over $K$ of degree $\le |\GL_{2g}(\FF_3)| \le 3^{4g^2}$ and unramified outside $S_3$; and (ii) $c(\sigma) = 1$ for all $\sigma \in I_v$ ($v \notin S_3$). Thus the $K$-twists inject into $H^1_{\mathrm{ur}, S_3}(G_K, \Gamma)$. Applying Lemma~\ref{lem:galois-descent} with $T = S_3$, $B = B_{\mathrm{Mink}}(2g)$, and $M_\Gamma = 3^{4g^2}$, and using $2\cN_{K, S_3} + \log(3^{4g^2}) \le 2\cN_{K, S} + (4g^2 + 2)\log 3$ from~\eqref{eq:Sm-shift}, yields $\cG_{\mathrm{desc}}(g, D, \cN_{K, S})$. Multiplying by Step~5 proves~\eqref{eq:Bpol-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unpol-shaf}]
Let $A \in \cS_{\mathrm{unpol}}(K, S, g)$. By Lemma~\ref{lem:height-bridge}(3) with $n = 1$, $h_{\mathrm{stab}}^{\mathrm{Fal}}(A) \le h_F(A) \le H_1(g, D, \cN_{K, S})$. By Gaudron--R\'emond~\cite[Theorem~1.9(2)]{GR23} (refining~\cite[Theorem~1.1]{GR14a}), every $g$-dimensional abelian variety $A/K$---with no simplicity or endomorphism restriction---admits a symmetric ample invertible sheaf $\cL$ defined over $K$ satisfying $\deg_{\cL}(A) \le \Pi(g, D, H_1)^{3/2}$. The associated $K$-polarization $\lambda = \phi_{\cL} : A \to A^\vee$ has Pfaffian degree $d = \chi(\cL) = \frac{1}{g!}\deg_{\cL}(A) \le \deg_{\cL}(A) \le d_0(g, D, H_1)$. Hence the forgetful map $\bigsqcup_{d=1}^{d_0(g, D, H_1)} \cS_{\mathrm{pol}}(K, S, g, d) \to \cS_{\mathrm{unpol}}(K, S, g)$ is surjective, and strict monotonicity of $\cB_{\mathrm{pol}}(g, D, d, \cN)$ in both $d$ and $\cN$ yields~\eqref{eq:Bunpol}. Replacing $H_1$ by any prescribed upper bound $H \ge 1$ on $h_F(A)$ avoids~\eqref{eq:prior-ht} altogether and yields~\eqref{eq:Bunpol-ht} independently of~\cite{Alp26}.
\end{proof}

\section{Effective Faltings Isogeny in Every Dimension}\label{sec:isogeny}

We now prove Theorem~\ref{thm:isogeny}. Part~(1) combines the stable height bound of Lemma~\ref{lem:height-bridge}(3) with Gaudron--R\'emond's period estimates~\cite{GR23,GR14b} and Minkowski--Mahler lattice reduction, while Part~(2) feeds Faltings's intrinsic mod-$2$ Galois algebra $M/2M$ directly into Proposition~\ref{prop:chebotarev}.

\begin{proof}[Proof of Theorem~\ref{thm:isogeny}]
\emph{(1)} By Lemma~\ref{lem:height-bridge}(3) with $n = 1$, $h_{\mathrm{stab}}^{\mathrm{Fal}}(A) \le h_F(A) \le H_1(g, D, \cN_{K, S})$, and likewise for $B$. Substituting into Gaudron--R\'emond~\cite[Theorem~1.9(1), (3)]{GR23} (improving~\cite[Theorem~1.4]{GR14a} and Masser--W\"ustholz~\cite{MW93,MW95}) yields~\eqref{eq:isog-deg} and $\vol(\End(A_L)) \le \Pi(g, D, H_1)^{g/2}$ for every extension $L/K$.

To deduce~\eqref{eq:end-basis}, equip $A/K$ with a $K$-polarization $\lambda = \phi_{\cL}$ of Pfaffian degree $d = \chi(\cL) \le \Pi(g, D, H_1)^{3/2}$ from~\cite[Theorem~1.9(2)]{GR23}, and consider the Euclidean lattice $(\End_K(A), \|\cdot\|_\lambda)$ of rank $r \le 4g^2$. Here the Rosati covolume is independent of $\lambda$, since changing $\lambda$ conjugates the Rosati involution by a positive symmetric automorphism of $\End_K(A)\otimes\RR$, whose adjoint action has determinant $1$~\cite[\S 2--\S 3]{GR14a}, \cite[\S 1.2]{GR23}; since $\Tr_{H_1(A,\QQ)}(f^\dagger \circ f) = 2\Tr_{T_0 A}(f^\dagger \circ f)$, the covolume of $(\End_K(A), \|\cdot\|_\lambda)$ is at most $2^{r/2}\vol(\End_K(A)) \le 2^{r/2}\Pi(g, D, H_1)^{g/2}$ under either trace convention. Because $d\lambda^{-1} \in \Hom_K(A^\vee, A)$, every nonzero $f \in \End_K(A)$ satisfies $d(f^\dagger \circ f) \in \End_K(A)$, whence $d\|f\|_\lambda^2 = \Tr_{H_1(A,\QQ)}(d f^\dagger \circ f) \in \ZZ_{>0}$ and $\lambda_1 \ge d^{-1/2} \ge \Pi(g, D, H_1)^{-3/4}$. By Minkowski's Second Theorem (with $\frac{2^r}{\vol(B_r)} \le (2r)^{r/2}$ as in Lemma~\ref{lem:minkowski-fields}),
\[
  \lambda_r \le \lambda_1^{-(r-1)} (2r)^{r/2} \cdot 2^{r/2}\Pi(g, D, H_1)^{g/2} \le (4r)^{r/2} \Pi(g, D, H_1)^{\frac{3}{4}(r-1) + \frac{g}{2}}.
\]
By Mahler's basis lemma~\cite[Ch.~V, Lemma~8]{Cas71}, $\End_K(A)$ admits a $\ZZ$-basis $\{f_1, \dots, f_r\}$ with $\|f_j\|_\lambda \le \max(1, \frac{j}{2})\lambda_j \le r \lambda_r \le 4g^2 (16g^2)^{2g^2} \Pi(g, D, H_1)^{3g^2 + g/2}$ (since $r \le 4g^2$), establishing~\eqref{eq:end-basis}. For $g = 1$, substituting $h_{\mathrm{stab}}^{\mathrm{Fal}}(E_1) \le h_F(E_1) \le \cN_{K, S} + C_{\mathrm{Ht}}(1, 1, D) + \frac{1}{2}\log\pi$ into~\cite[Theorem~1.4]{GR14b} directly gives~\eqref{eq:isog-g1}.

\emph{(2)} Assume $A$ and $B$ are not $K$-isogenous. Let $\rho_A, \rho_B : G_K \to \GL_{2g}(\ZZ_2)$ denote the $2$-adic Galois representations on $T_2(A)$ and $T_2(B)$. By N\'eron--Ogg--Shafarevich, $\rho := (\rho_A, \rho_B) : G_K \to M_{2g}(\ZZ_2) \times M_{2g}(\ZZ_2)$ factors through $G_{K, S_2} := \Gal(K_{S_2}/K)$, where $K_{S_2}$ is the maximal extension of $K$ unramified outside $S_2 = S \cup \{v \mid 2\}$.

Let $M \subset M_{2g}(\ZZ_2) \times M_{2g}(\ZZ_2)$ be the $\ZZ_2$-subalgebra generated by $\rho(G_{K, S_2})$. Because $M_{2g}(\ZZ_2) \times M_{2g}(\ZZ_2) \cong \ZZ_2^{8g^2}$ is a free $\ZZ_2$-module of rank $8g^2$ and $\ZZ_2$ is a PID, $M$ is free of rank $r \le 8g^2$. The $\ZZ_2$-linear functional $\tau : M \to \ZZ_2$, $\tau(X, Y) := \tr(X) - \tr(Y)$, is not identically zero on $M$: otherwise $\tr(\rho_A(\sigma)) = \tr(\rho_B(\sigma))$ for all $\sigma \in G_K$, whence Brauer--Nesbitt and Faltings's semisimplicity and isogeny theorems~\cite[\S 5, Satz~3 \& Satz~4]{Fal83} would imply $V_2(A) \cong V_2(B)$ and $A \sim_K B$, a contradiction.

Thus $\tau(M) = 2^k \ZZ_2$ for a unique integer $k \ge 0$, and the rescaled mod-$2$ reduction $\bar\tau : M/2M \to \FF_2$, $\bar\tau(m + 2M) := 2^{-k} \tau(m) \bmod 2$, is a well-defined nonzero $\FF_2$-linear functional on $M/2M$ inheriting conjugation invariance from $\tau$. Since $2M$ is open in $M$, the reduction $\bar\rho : G_{K, S_2} \to (M/2M)^\times$, $\sigma \mapsto \rho(\sigma) \bmod 2M$, is continuous, with finite image $H := \bar\rho(G_{K, S_2})$ and fixed field $L := \overline{K}^{\ker(\bar\rho)}$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item $L/K$ is a finite Galois extension with $\Gal(L/K) \cong H$, unramified outside $S_2$;
  \item $|H| \le |(M/2M)^\times| \le 2^r - 1 < 2^{8g^2}$, independent of $A, B, K, S$, and $k$;
  \item because $H$ spans $M/2M$ over $\FF_2$ and $\bar\tau \neq 0$, the conjugation-invariant subset $C_{\mathrm{sep}} := \{h \in H : \bar\tau(h) = 1\}$ is a nonempty union of conjugacy classes of $H$ ($|C_{\mathrm{sep}}| \ge 1$).
\end{enumerate}
By Proposition~\ref{prop:chebotarev} applied to $L/K$, $T = S_2$, and $C = C_{\mathrm{sep}}$, there exists a finite place $\fp \notin S_2$ with $\Frob_\fp \in C_{\mathrm{sep}}$ and
\[
  N\fp \le c_{\mathrm{Ch}} \cdot \frac{|H|^2}{|C_{\mathrm{sep}}|} \cdot (1 + \log|H|)^2 \cdot \cM_{K, S_2}^2.
\]
Since $|H| < 2^{8g^2}$, $|C_{\mathrm{sep}}| \ge 1$, $1 + \log|H| \le 1 + 8g^2 \log 2 < 7 g^2$ (for all $g \ge 1$), and $\cM_{K, S_2} \le \cM_{K, S} + D\log 2 < 2 \cM_{K, S}$ by~\eqref{eq:Sm-shift}, we obtain (using $4 \cdot 49 = 196 < 200$)
\[
  N\fp \le 200 c_{\mathrm{Ch}} \cdot g^4 \cdot 2^{16 g^2} \cdot \left(\log|\Delta_K| + \sum_{v \in S} \log Nv + D\right)^2.
\]
For this prime $\fp \notin S_2$, $2^{-k}(a_\fp(A) - a_\fp(B)) \equiv \bar\tau(\bar\rho(\Frob_\fp)) = 1 \pmod 2$, so $a_\fp(A) \neq a_\fp(B)$.
\end{proof}

\begin{remark}[Relation to prior effective Faltings--Serre bounds]\label{rem:faltings-serre}
The combination of Faltings's $\ell$-adic method~\cite[\S 6, pp.~362--363]{Fal83} with effective Chebotarev under GRH has a distinguished history. For non-isogenous elliptic curves over $\QQ$, Serre~\cite[\S 8.3, Th\'eor\`eme~21, pp.~191--196]{Ser81} obtained an $O((\log N)^2 (\log\log N)^c)$ bound on the least trace-separating prime using effective Chebotarev without modularity, and noted in~\cite[Note~632.6]{Ser86} that Faltings's $\ell$-adic method removes the $\log\log$ factor. Achter~\cite[Lemma~1.2]{Ach05} extended effective GRH isogeny testing to arbitrary pairs of non-$K$-isogenous $g$-dimensional abelian varieties over a number field $K$, choosing an auxiliary prime $\ell \notin S$ and spanning the $\ell$-adic image algebra by Frobenius elements. Greni\'e~\cite{Gre07} generalized the Faltings--Serre criterion to $n$-dimensional $p$-adic Galois representations whose residual image is a $p$-group. Recently, Mayle and Wang made the GRH cutoffs numerically explicit via Bach--Sorenson~\cite{BS96} for non-CM elliptic curves over $\QQ$~\cite[Theorem~2]{MW24a} and---separating traces up to sign ($a_\fp(A_1) \neq \pm a_\fp(A_2)$) with a polynomial-in-$g$ prefactor---for pairs of non-$\overline{K}$-isogenous principally polarized abelian varieties with open $\GSp_{2g}(\widehat{\ZZ})$ adelic Galois image~\cite[Theorem~1.7]{MW25} (using an auxiliary prime $\ell_g \nmid 2g$).

Theorem~\ref{thm:isogeny}(2) refines this line of work by working uniformly for arbitrary $g$-dimensional abelian varieties $A, B/K$ with the single fixed prime $\ell = 2$ (independent of $S$ and $g$) and the intrinsic mod-$2$ quotient $M/2M$, giving the all-$g$ cutoff $200 c_{\mathrm{Ch}} g^4 2^{16g^2}\cM_{K, S}^2$ with an effectively computable constant $C_0 = 200 c_{\mathrm{Ch}}$ and no $\log\log$ loss. Note also that because the final step of Theorem~\ref{thm:isogeny}(2) uses only $|C_{\mathrm{sep}}| \ge 1$, the same $O(g^4 2^{16g^2}\cM_{K, S}^2)$ order follows from ERH alone via~\cite{LO77,BS96}, while Proposition~\ref{prop:chebotarev} yields an additional $|C_{\mathrm{sep}}|^{-1}$ saving from Artin holomorphy whenever $|C_{\mathrm{sep}}|$ is large.
\end{remark}

\section{Unfixed-\texorpdfstring{$S$}{S} Effective Lang--Silverman--Shafarevich Northcott Bounds}\label{sec:northcott}

We prove two elementary auxiliary lemmas---an explicit count of bad-reduction loci of bounded logarithmic norm sum and an isotypic single-generating-point construction---and then deduce Theorem~\ref{thm:northcott} from Section~\ref{subsec:prior}(iv) and Theorem~\ref{thm:unpol-shaf}. Figure~\ref{fig:northcott-phase} illustrates the resulting phase plane, height gap, linear bad-reduction cone, and finite Northcott slice.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.96\textwidth]{fig3_northcott_phase.pdf}
  \caption{Phase plane of Theorem~\ref{thm:northcott} in the generating canonical height $\hat{h}_c(P)$ and unfixed bad-reduction logarithmic conductor $\sum_{w \in S} \log Nw$. Section~\ref{subsec:prior}(iv) excludes the vertical height gap $\hat{h}_c(P) < B_{\mathrm{LS}}(g, D)^{-1}$ (forcing $\cS_{\mathrm{pt}} = \emptyset$) and supplies a bad-reduction locus $S$ lying below the linear cone $\sum_{w \in S} \log Nw \le B_{\mathrm{LS}}(g, D)\hat{h}_c(P)$ (white region above excluded for the minimal bad-reduction locus). Imposing $\hat{h}_c(P) \le H$ isolates the bold hatched finite Northcott slice ($\blacklozenge$), over which Lemma~\ref{lem:bad-sets} bounds the candidate sets $S$ and Theorem~\ref{thm:unpol-shaf} counts classes per $S$; Lemma~\ref{lem:single-gen} reduces generating sets ($\le t$) and $r$-tuples ($\reg \le R$) to the corresponding single-point cutoffs.}
  \label{fig:northcott-phase}
\end{figure}

\begin{lemma}[Counting bad-reduction sets of bounded log-norm sum]\label{lem:bad-sets}
Let $K$ be a number field of degree $D = [K:\QQ]$, and let $X \ge 0$. Then
\begin{equation}\label{eq:bad-sets}
  \#\left\{S \subset M_K^0 \;\middle|\; \sum_{w \in S} \log Nw \le X\right\} \le 2^D e^{2X}.
\end{equation}
\end{lemma}

\begin{proof}
The map $S \mapsto \prod_{w \in S} \fp_w$ injects such sets into nonzero integral ideals of norm $\le M := \lfloor e^X \rfloor$. Because each rational prime $p$ splits into at most $D$ primes of $\cO_K$, the number $a_K(n)$ of integral ideals of norm $n$ satisfies $a_K(n) \le \tau_D(n)$ (the coefficients of $\zeta(s)^D$), whence $\sum_{n=1}^M a_K(n) \le M^2 \sum_{n=1}^\infty \tau_D(n)/n^2 = M^2 (\pi^2/6)^D < 2^D e^{2X}$.
\end{proof}

To handle generating sets and bounded-regulator $r$-tuples by reduction to a single generating point, we use Poincar\'e complete reducibility and Minkowski's Second Theorem.

\begin{lemma}[A single generating point of controlled height]\label{lem:single-gen}
Let $A/K$ be an abelian variety of dimension $g \ge 1$ over a number field $K$ of degree $D = [K:\QQ]$, with a projective embedding $c : A \hookrightarrow \PP^{m-1}_K$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{(Generating set.)} If $\Sigma \subset A(K)$ generates $A$ up to endomorphisms and isogeny and $\hat{h}_c(P) \le t$ for all $P \in \Sigma$, then there exists $P_\star \in A(K)$ such that $\{P_\star\}$ generates $A$ and $\hat{h}_c(P_\star) \le g^4\, t$.
  \item \emph{(Generating $r$-tuple.)} If $P_1, \dots, P_r \in A(K)$ are $\ZZ$-linearly independent, $\{P_1, \dots, P_r\}$ generates $A$, and $\reg_c(P_1, \dots, P_r) \le R$, then there exists $P_\star \in A(K)$ such that $\{P_\star\}$ generates $A$ and $\hat{h}_c(P_\star) \le g^4 r^r B_{\mathrm{LS}}(g, D)^{r - 1} R$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} By Poincar\'e's complete reducibility theorem, there exist pairwise non-$K$-isogenous $K$-simple abelian varieties $B_1, \dots, B_s$ ($1 \le s \le g$), integers $k_i \ge 1$ with $\sum_{i=1}^s k_i \dim B_i = g$, an integer $N \ge 1$, and $K$-isogenies $\varphi : A \to \prod_{i=1}^s B_i^{k_i}$ and $\psi : \prod_{i=1}^s B_i^{k_i} \to A$ satisfying $\psi\circ\varphi = [N]_A$ and $\varphi\circ\psi = [N]$. Write $\varphi = (\varphi_1, \dots, \varphi_s)$. Since $\Hom_K(B_j, B_i) = 0$ for $j \neq i$, the image $(\varphi_i \circ [N] \circ f)(P)$ depends only on $\varphi_i(P)$ for every $f \in \End_K(A)$. Because $B_i^{k_i}(K)_{\mathrm{tors}}$ is finite (Mordell--Weil) and $\varphi_i$ is dominant, Zariski density of the set $\{Q \in A(K) : nQ \in \End_K(A)\cdot \Sigma\}$ yields a point $Q_i \in \Sigma$ with $\varphi_i(Q_i)$ non-torsion for each $i = 1, \dots, s$.

For $\mathbf{c} = (c_1, \dots, c_s) \in \{0, 1, \dots, s\}^s$, set $P_{\mathbf{c}} := \sum_{j=1}^s c_j Q_j$. For fixed $i$ and $(c_j)_{j \neq i}$, at most one $c_i \in \{0, \dots, s\}$ makes $\varphi_i(P_{\mathbf{c}})$ torsion. Since $s(s+1)^{s-1} < (s+1)^s$, some $P_\star := P_{\mathbf{c}}$ has $\varphi_i(P_\star)$ non-torsion for every $i$. Picking a non-torsion coordinate $p_i \in B_i(K)$ of $\varphi_i(P_\star)$ and setting $f_{i,l} := \psi \circ u_{i,l} \circ \varphi \in \End_K(A)$ (where $u_{i,l}$ projects the $p_i$-coordinate onto the $(i, l)$-factor), the subgroup $M_0 := \sum_{i,l} \ZZ f_{i,l}(P_\star) \subseteq \End_K(A)\cdot P_\star$ maps under $\varphi$ onto $\prod_{i,l} \ZZ(N p_i)$, which is Zariski dense in $\prod B_i^{k_i}$ since each $B_i$ is $K$-simple. Because $\varphi$ is finite, $\overline{M_0} = A$, so $\{P_\star\}$ generates $A$ (with $n = 1$). Since $\sqrt{\hat{h}_c}$ is a seminorm (Section~\ref{subsec:prior}), $\sqrt{\hat{h}_c(P_\star)} \le (\sum_{j=1}^s c_j)\sqrt{t} \le s^2\sqrt{t}$, giving $\hat{h}_c(P_\star) \le g^4 t$.

\emph{(2)} On $\Lambda := \ZZ P_1 \oplus \dots \oplus \ZZ P_r$, $\hat{h}_c$ is positive-definite of determinant $\reg_c(P_1, \dots, P_r) \le R$. Its successive minima satisfy $\lambda_1^2 \ge B_{\mathrm{LS}}(g, D)^{-1}$ by Section~\ref{subsec:prior}(iv), and by Minkowski's Second Theorem~\cite[Ch.~VIII, Theorem~V]{Cas71},
\[
  \lambda_1^2 \cdots \lambda_r^2 \le \frac{4^r \Gamma(r/2 + 1)^2}{\pi^r} R \le r^r R
\]
(with equality at $r = 1$, and for $r \ge 2$ using $\Gamma(r/2+1) \le (r/2)^{r/2}$ inductively so $4^r\Gamma(r/2+1)^2/\pi^r \le (2/\pi)^r r^r < r^r$). Thus $\lambda_r^2 \le r^r B_{\mathrm{LS}}(g, D)^{r-1} R$. Choosing $r$ independent vectors $v_1, \dots, v_r \in \Lambda$ attaining $\hat{h}_c(v_j) \le \lambda_r^2$ gives a finite-index sublattice $\Lambda' \subseteq \Lambda$, so $\{v_1, \dots, v_r\}$ generates $A$ (enlarging $n$ by $[\Lambda : \Lambda']$). Applying~(1) yields $P_\star$ with $\hat{h}_c(P_\star) \le g^4 r^r B_{\mathrm{LS}}(g, D)^{r-1} R$.
\end{proof}

Combining Lemmas~\ref{lem:bad-sets} and~\ref{lem:single-gen} with Section~\ref{subsec:prior}(iv) and Theorem~\ref{thm:unpol-shaf} now yields Theorem~\ref{thm:northcott}.

\begin{proof}[Proof of Theorem~\ref{thm:northcott}]
\emph{(1)} For $[A] \in \cS_{\mathrm{pt}}(K, g, H)$, Section~\ref{subsec:prior}(iv) gives $1 \le B_{\mathrm{LS}}(g, D)\hat{h}_c(P) \le B_{\mathrm{LS}}(g, D) H$ (so the set is empty if $H < B_{\mathrm{LS}}(g, D)^{-1}$) and a finite bad-reduction set $S \subset M_K^0$ with $\sum_{w \in S}\log Nw \le B_{\mathrm{LS}}(g, D) H$. Summing Theorem~\ref{thm:unpol-shaf} over all at most $2^D \exp(2 B_{\mathrm{LS}}(g, D) H)$ sets $S$ (Lemma~\ref{lem:bad-sets}) proves~\eqref{eq:northcott-pt}.

\emph{(2) and (3)} If $t < B_{\mathrm{LS}}(g, D)^{-1}$ (resp.\ $R < (B_{\mathrm{LS}}(g, D) r)^{-r}$), Section~\ref{subsec:prior}(iv) forces emptiness. Otherwise, Lemma~\ref{lem:single-gen} produces a single generating point $P_\star \in A(K)$ with $\hat{h}_c(P_\star) \le g^4 t$ (resp.\ $\hat{h}_c(P_\star) \le g^4 r^r B_{\mathrm{LS}}(g, D)^{r-1} R$). Applying Section~\ref{subsec:prior}(iv) to $P_\star$ yields a finite bad-reduction set $S$ with $\sum_{w \in S} \log Nw \le X_t$ (resp.\ $X_{r,R}$), and combining Lemma~\ref{lem:bad-sets} with Theorem~\ref{thm:unpol-shaf} proves~\eqref{eq:northcott-set} and~\eqref{eq:northcott-reg}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Our four theorems resolve the qualitative-to-effective gap across Shafarevich finiteness, Faltings isogeny, and unfixed-conductor Northcott counting, while leaving sharp quantitative horizons open in each direction. For fixed $(g, D, d)$, Theorem~\ref{thm:pol-shaf} already gives $\cB_{\mathrm{pol}}(g, D, d, \cN_{K, S}) = \exp(O_{g, D, d}(\cN_{K, S}))$ (polynomial in the conductor $\exp(\cN_{K, S})$, albeit with an exponent exponential in $g^2$ and polynomial in $d^{O(g^2)}$), whereas removing the polarization bound in Theorem~\ref{thm:unpol-shaf} (whose height-indexed variant~\eqref{eq:Bunpol-ht} holds independently of~\cite{Alp26}) yields $\cB_{\mathrm{unpol}}(g, D, \cN_{K, S}) = \exp(\mathrm{poly}_{g, D}(\cN_{K, S}))$, which carries over to Theorem~\ref{thm:northcott}. Determining whether the unpolarized Shafarevich count (and the unfixed-$S$ Northcott count) can be brought down to $\exp(O_{g, D}(\cN_{K, S}))$---and whether the fixed-$(g, D, d)$ polarized exponent can be made polynomial in $(g, D, d)$---remains open.

Two especially sharp quantitative questions arise from the exponents in Theorem~\ref{thm:isogeny}. In Theorem~\ref{thm:isogeny}(1), our minimal $K$-isogeny degree bound has exponent $4g^2$ in $\cN_{K, S}$ (inherited from~\cite[Theorem~1.9]{GR23}, giving exponent $4$ even at $g = 1$), whereas~\eqref{eq:isog-g1} achieves exponent $2$ for $\overline{K}$-isogenies of elliptic curves via~\cite{GR14b}. For $g$-fold products $A = E^g$, $B = (E')^g$ of non-CM $K$-isogenous elliptic curves of minimal $K$-isogeny degree $d_0$, the bad-reduction locus $S$ and $\cN_{K, S}$ do not depend on $g$, while every $K$-isogeny $E^g \to (E')^g$ has degree at least $d_0^g$. Thus any polynomial bound $\deg \ll \cN_{K, S}^e$ for elliptic curves naturally lifts to exponent $eg$ on $g$-fold products (giving $2g$ from an elliptic quadratic bound), whereas for geometrically simple varieties no such product-scaling inflation occurs.

\begin{conjecture}[Linear-in-$g$ and geometrically simple quadratic minimal isogeny degree]\label{conj:quad-isog}
For every pair of integers $g, D \ge 1$, there exists an effectively computable constant $C_1(g, D) > 0$ such that for every number field $K$ of degree $D$ and every finite set $S \subset M_K^0$, any two $K$-isogenous $g$-dimensional abelian varieties $A, B/K$ with good reduction outside $S$ are linked by a $K$-isogeny $\phi : A \to B$ of degree
\[
  \deg(\phi) \le C_1(g, D) \cdot \cN_{K, S}^{2g},
\]
and moreover $\deg(\phi) \le C_1(g, D) \cdot \cN_{K, S}^2$ whenever $A$ is geometrically simple.
\end{conjecture}

Similarly, in Theorem~\ref{thm:isogeny}(2), the fixed-prime $\ell = 2$ Faltings--Serre quotient $M/2M$ removes all modularity, principal-polarization, and open-image assumptions as well as any $\log\log$ loss, while incurring the exponential-in-$g^2$ dimensional factor $2^{16g^2}$. Motivated by the dimension of $\GSp_{2g}$ ($\dim \GSp_{2g} = 2g^2 + g + 1$), the polynomial-in-$g$ bounds available under open-image assumptions~\cite{MW25}, and the reductive algebraic structure of the Zariski closure of $\rho(G_K)$ (whose Rankin--Selberg $L$-functions have degree $O(g^2)$ rather than $2^{O(g^2)}$), we suspect that the exponential dependence on $g^2$ is an artifact of bounding $|H| \le |(M/2M)^\times|$.

\begin{conjecture}[Polynomial-in-$g$ separating prime cutoff]\label{conj:poly-sep}
There exist effectively computable absolute constants $C_2, \kappa > 0$ such that for every number field $K$, every finite set $S \subset M_K^0$, every integer $g \ge 1$, and every pair of non-$K$-isogenous $g$-dimensional abelian varieties $A, B/K$ with good reduction outside $S$, there exists a finite place $\fp \notin S$ (where $a_\fp$ denotes the Frobenius trace at $\fp$ on $V_\ell$ for any $\ell \nmid N\fp$) with $a_\fp(A) \neq a_\fp(B)$ and
\[
  N\fp \le C_2 \cdot g^\kappa \cdot \left(\log|\Delta_K| + \sum_{v \in S} \log Nv + [K:\QQ]\right)^2.
\]
\end{conjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}